\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,top=1in,bottom=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds,calc}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163957}
\definecolor{jade}{HTML}{086B68}
\definecolor{rust}{HTML}{A74D25}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=jade,urlcolor=jade,
pdfauthor={Qian Peng and Peiwei Wu},
pdftitle={Testing and Finding Unique Minimum-Cost Perfect Matchings in Deterministic NC²}]{hyperref}
\usepackage{fancyhdr}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem*{example}{Example}

\newcommand{\NC}{\mathrm{NC}}
\newcommand{\AC}{\mathrm{AC}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\calN}{\mathcal{N}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\poly}{poly}

\title{\vspace{-1.6em}\color{ink}\bfseries Testing and Finding Unique Minimum-Cost\\Perfect Matchings in Deterministic NC$^2$}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\qquad Peiwei Wu}
\date{December 23, 2026; expanded December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
Deterministic logspace-uniform $\NC^2$ decides whether a simple undirected graph with polynomially bounded signed integer edge costs has a unique minimum-cost perfect matching and returns it if so. No matching or uniqueness promise is supplied. This answers the weighted nonbipartite question of Hoang, Mahajan and Thierauf.

For a polynomial bound $B$, we list all optima or all perfect matchings up to a given cost in $\NC^2$ when the requested family has size in $[1,B]$. Otherwise we return a common failure symbol. On success let $a$ be the largest listed cost and $g$ the gap from $a$ to the least unlisted cost. For finite $g$, we count matchings at every cost in $[a,a+2g)$ in $\NC^2$, include the endpoint in $\NC^3$, and find a matching of cost $a+g$ in $\NC^3$. The next layer can be exponentially large. The counts and search can also prescribe the number of red edges.

The certificate uses a symmetric matrix whose inverse has zero diagonal. Tight odd cuts constrain its log-determinant series, and the shortest cycles of minimum mean cost change all contribute with coefficient one. Given a perfect matching, this gives the signed minimum mean, shortest minimizing length and exact multiplicity in $\NC^2$, and a shortest minimizer in $\NC^3$.
\end{abstract}

\section{Introduction}

A determinant can produce a perfect matching of cost two even when two cheaper matchings have cost zero. On $K_4$, give edges $03,12$ cost one and the other edges cost zero. With vertices ordered $0,1,2,3$, the Pfaffian of the weighted skew matrix is
\[
 z^{w(01)+w(23)}-z^{w(02)+w(13)}+z^{w(03)+w(12)}=1-1+z^2.
\]
The determinant is $z^4$. The usual edge-deletion test at its first nonzero degree returns $\{03,12\}$. Even checking that the returned edges cover every vertex once leaves the error undetected.

This example separates two tasks. Under a uniqueness promise one can recover the optimum by determinants. To dispense with the promise one must also test a proposed solution against \emph{all} competitors. In bipartite graphs Hoang, Mahajan and Thierauf~\cite[Section~4]{hmt06} did this by testing for a nonpositive alternating cycle. In general graphs the directed walk used for this test can go around two odd cycles and traverse their connecting matched edge twice. Such a walk need not give a second matching. We give a signed alternating-cycle test for general graphs and use it both to certify a single optimum and to certify a whole list.

\subsection{Results and model}

Let $G=(V,E)$ be a simple undirected graph on $n$ labelled vertices. We use a presence bit and a signed binary cost for each potential edge. For each fixed positive integer $c$, the family handles $|w(e)|\le W=(n+2)^c$. This is a magnitude bound. The number of coefficient slots below depends polynomially on $W$. Write $w(M)=\sum_{e\in M}w(e)$ and, for even $n$, $m=n/2$. All circuits are deterministic and logspace-uniform. By $\NC^k$ we mean bounded fan-in Boolean circuits of polynomial size and depth $O(\log^k(n+2))$ whose wiring, including output positions, can be generated on $1^n$ in $O(\log(n+2))$ space. We use edge masks, binary integers, and exact ratios represented by a numerator and a positive denominator. Variable-length outputs occupy padded arrays with validity bits.

\begin{theorem}[Weighted uniqueness without a promise]\label{thm:unique}
Given $G,w$ alone, one can decide in $\NC^2$ whether there is a unique minimum-cost perfect matching and return it on yes instances.
\end{theorem}

For a supplied perfect matching $M$, write $i^*$ for the mate of $i$. An $M$-alternating cycle is a simple cycle alternating between $M$ and $E\setminus M$, counted once as an edge set. Its pair length, cost change and mean are
\[
 d(C)=|C\setminus M|,\qquad b(C)=w(C\setminus M)-w(C\cap M),\qquad b(C)/d(C).
\]
Thus $2\le d(C)\le m$. The certificate computes more than the sign of the best exchange.

\begin{theorem}[Signed minimum-mean alternating cycles]\label{thm:minmean}
Given $G,w,M$ as above, the following hold.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In $\NC^2$ one can test whether an $M$-alternating cycle exists. If so, one can compute in $\NC^2$ the lexicographic minimum
\[
 (\mu,d)=\min_C\bigl(b(C)/d(C),d(C)\bigr)
\]
and the exact number of cycles attaining this pair.
\item Optimality and unique optimality of $M$ are decidable in $\NC^2$. In the presence of cycles the respective tests are $\mu\ge0$ and $\mu>0$. Both hold if there is no cycle.
\item In $\NC^3$ one can return a cycle attaining $(\mu,d)$ whenever one exists.
\end{enumerate}
\end{theorem}

\begin{corollary}[Zero costs]\label{cor:uniquepm}
Unpromised unweighted unique perfect matching, including recovery on yes instances, and correctness of multiplicative linear logic proof structures with Mix ($\mathrm{MixCorr}$) are in $\NC^2$.
\end{corollary}

The following counting result does not bound the size of the second cost layer. To see the possible size, take a chain of $k$ directed diamonds (two internally disjoint two-arc paths between consecutive junctions) and one return arc from the last junction to the first. Replace each vertex $v$ by a matched pair $v^-v^+$ and each arc $u\to v$ by $u^+v^-$. Give the return edge cost one and every other edge cost zero. Every alternating cycle uses the return edge, so the base matching is uniquely cheapest and exactly $2^k$ matchings have cost one.

\newpage
\begin{theorem}[Counting through twice the first gap]\label{thm:firstgap}
Suppose Theorem~\ref{thm:unique} returns $M$. Put $a_0=w(M)$ and $g=\min_{N\ne M}(w(N)-a_0)$, with $\min\varnothing=\infty$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In $\NC^2$ one can compute $a_0,g$ and the exact number of perfect matchings of each integer cost in $[a_0,a_0+2g)$. If $g=\infty$, the output is an infinity flag and the singleton table with count one at $a_0$, with all other counts zero.
\item For finite $g$, one can count matchings of cost $a_0+2g$ and return one of cost $a_0+g$ in $\NC^3$.
\end{enumerate}
\end{theorem}

A short partition argument extends these results to ties. A \emph{cost layer} comprises all perfect matchings of one cost. We allow a cutoff through several complete layers.

\begin{theorem}[Certified lists and the next cost layer]\label{thm:list}
Fix a positive integer $C$. Given $G,w$, a bound $1\le B\le(n+2)^C$ and an integer $T\in[-mW,mW]$ for even $n$, let
\[
 \mathcal A_T=\{N:\ N\text{ is a perfect matching of }G,\ w(N)\le T\}.
\]
For odd $n$ take this family to be empty.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In $\NC^2$ one can return $\mathcal A_T$ in lexicographic mask order and its size when $1\le |\mathcal A_T|\le B$. In all other cases the output is the same symbol $\bot$. The same guarantee holds with $\mathcal A_T$ replaced by the family of all minimum-cost perfect matchings, without supplying $T$ or the optimum cost.
\item On success let $a$ be the largest listed cost and $q$ the least unlisted cost, with $q=\infty$ if the list exhausts all matchings. One can compute $q$ in $\NC^2$. For finite $q$ one can count exactly at each integer cost in $[a,2q-a)$ in $\NC^2$, count at $2q-a$ in $\NC^3$, and return one matching of cost $q$ in $\NC^3$.
\item For a second signed integer weight $|r(e)|\le R_0$ with a fixed polynomial bound $R_0$, one can tabulate the counts in (2) by $r(N)$ within the same bounds. For finite $q$ and an integer $t\in[-mR_0,mR_0]$ one can return in $\NC^3$ a matching $N$ of cost $q$ with $r(N)=t$, or report that none exists.
\end{enumerate}
\end{theorem}

In particular, $r$ may indicate red edges. For the optimum list with a next cost, $q=a+g$ and $2q-a=a+2g$. The restriction to the first omitted layer for search is important. Neither an arbitrary exact cost nor a witness at the closed endpoint is promised. We also do not distinguish infeasibility from too many optima when the optimum list fails.

\subsection{Prior work}

\paragraph{Uniqueness.}
The unweighted recognition question is attributed to Lov\'asz by Kozen, U.~Vazirani and V.~Vazirani~\cite{kvv85}. Their valid result is for bipartite graphs~\cite[footnote~13]{nguyen20}. Rabin and Vazirani~\cite[Section~4]{rv89} give the determinant candidate under uniqueness. Nguy\~{\^e}n~\cite[Conjecture~4.7 and Proposition~4.8]{nguyen20} separates the problem with no candidate from the problem with a supplied matching and relates both to proof nets. Shevtsov~\cite[Theorem~1 and Lemma~3]{shevtsov26} obtained unpromised unweighted uniqueness in logspace-uniform $\NC^2$ even for loopless multigraphs. His path-consistency test decides whether a supplied matching can gain an edge in cardinality. Applying it after each matched-edge deletion also gives the existence test at zero costs and hence, by Nguy\~{\^e}n's translation, the proof-net bound. Corollary~\ref{cor:uniquepm} gives a different proof.

Hoang, Mahajan and Thierauf~\cite[Section~4 and concluding questions]{hmt06} ask whether weighted uniqueness on nonbipartite graphs is in $\NC$. Theorem~\ref{thm:unique} answers this for polynomially bounded weights. Their bipartite algorithm already combines lowest-degree extraction, edge deletions and a test against nonpositive exchanges. Our contribution to this reduction is the test on general graphs. The sign of an individual edge cost is inessential for perfect matchings, since a common shift preserves all comparisons. The signed \emph{change} along a cycle remains essential even after such a shift. Our earlier shortest-augmentation algorithm~\cite[Theorem~2]{pw26} assumes zero costs on the matching and positive costs elsewhere. Matched-edge deletion gives an unweighted $\NC^3$ test from that result, but a common shift cannot enforce those edge conditions for general comparisons.

\paragraph{Small families and distinct costs.}
Grigoriev and Karpinski~\cite{gk87} studied bipartite graphs with polynomially bounded permanent. Agrawal, Hoang and Thierauf~\cite[Theorem~8]{aht07} construct a polynomially bounded weight layer in general graphs in $\NC^2$ under a size promise, even if other layers are large. See also Hoang~\cite{hoang10} for restricted families. We use their small-family hashing idea. On arbitrary inputs it can miss solutions in a crowded layer. Shevtsov~\cite[Theorem~2 and Section~6]{shevtsov26} certifies bounded lists for separable concave vertex-degree rewards by testing absent branches of a prefix tree. Such rewards are constant on perfect matchings. Here we allow independent edge costs and retain only the branching positions of the proposed list. This partitions \emph{all} matchings into subgraphs, each containing just one listed matching. Testing that matching and finding its gap certify completeness. Summing over the same partition counts the next layer without any size promise on it.

The classical $K$-best problem orders individual solutions~\cite{ch87}. El Maalouly, Haslebacher, Taubner and Wulf~\cite[Theorem~9]{ehtw25} instead find the $\ell$-th distinct weight by forcing at most $2(\ell-1)$ edges, giving sequential time $n^{O(\ell)}$ even for binary weights. Their result allows arbitrarily many earlier solutions. Theorem~\ref{thm:list} bounds the total number of earlier solutions, allows polynomially many distinct earlier costs, and gives parallel counting as well as search.

\paragraph{Relation to general matching.}
The isolation method of Mulmuley, U.~Vazirani and V.~Vazirani~\cite{mvv87} uses randomness to make an optimum unique. Theorem~\ref{thm:unique} tests given costs. It supplies no deterministic isolating family for every graph. Related search results include quasi-$\NC$ for general graphs~\cite{st17}, planar matching in $\NC$ and a reduction to weighted decision~\cite{av18,av20}, and deterministic $\NC$ for polynomially weighted bipartite matching~\cite[Theorem~1.1]{cggrt26}, with a simplified bipartite detection criterion in~\cite{ks26}.

\subsection{Why the certificate works}

Let $J$ be the mate permutation of $M$ and let $A$ be the symmetric matrix of off-matching variables $x_e$. The difficulty is to exclude walks that reuse a matched edge to join odd cycles, while keeping both orientations of a genuine cycle with the same sign. We choose a formal diagonal $D$ so that
\[
 K=J-A+D,\qquad F=K^{-1},\qquad F_{ii}=0,
 \qquad L=-\tfrac12\log(\det K/\det J).
\]
The diagonal disappears on differentiation, giving $\partial L/\partial x_{ij}=F_{ij}$. More importantly, it controls the support of $L$.

Consider an odd cut with a single matched edge $pq$. Scale the cut, including $pq$, by $t$. After eliminating all vertices except $p,q$, the inverse-diagonal condition makes both diagonal entries of the remaining block zero. Its off-diagonal entry is $t$ times a unit. The apparent pole in the other diagonal equations cancels because every term in the numerator crosses the cut. Thus the normalized log determinant has no negative powers of $t$. For each monomial this says that its change vector respects this tight odd cut. Together with balance at mates, the inequalities put the vector in the tangent cone of the perfect matching polytope (Section~\ref{sec:series}).
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\begin{scope}[shift={(0,0)}]
\node[anchor=west,font=\bfseries\footnotesize,text=ink] at (0,4.10) {(a) A tight odd cut at $M$};
\draw[rounded corners=5pt,fill=ink!5,draw=ink!55,dashed] (0.05,1.15) rectangle (2.65,3.70);
\draw[rounded corners=5pt,fill=jade!5,draw=jade!55,dashed] (4.15,1.15) rectangle (6.75,3.70);
\node[anchor=west,font=\scriptsize\bfseries,text=ink] at (0.20,3.46) {$S$ (odd)};
\node[anchor=east,font=\scriptsize\bfseries,text=jade] at (6.60,3.46) {$\bar{S}$ (odd)};

\node[circle,fill=ink!20,draw=ink,inner sep=1.7pt] (s1) at (0.55,1.70) {};
\node[circle,fill=ink!20,draw=ink,inner sep=1.7pt] (s2) at (1.45,1.70) {};
\draw[very thick,ink] (s1)--(s2);
\node[circle,fill=ink!20,draw=ink,inner sep=1.7pt] (s3) at (0.55,2.40) {};
\node[circle,fill=ink!20,draw=ink,inner sep=1.7pt] (s4) at (1.45,2.40) {};
\draw[very thick,ink] (s3)--(s4);
\node[font=\scriptsize,text=ink!80] at (1.05,1.35) {block $B_S$};

\node[circle,fill=jade!20,draw=jade,inner sep=1.7pt] (t1) at (5.35,1.70) {};
\node[circle,fill=jade!20,draw=jade,inner sep=1.7pt] (t2) at (6.25,1.70) {};
\draw[very thick,jade] (t1)--(t2);
\node[circle,fill=jade!20,draw=jade,inner sep=1.7pt] (t3) at (5.35,2.40) {};
\node[circle,fill=jade!20,draw=jade,inner sep=1.7pt] (t4) at (6.25,2.40) {};
\draw[very thick,jade] (t3)--(t4);
\node[font=\scriptsize,text=jade!80] at (5.75,1.35) {block $B_{\bar{S}}$};

\node[circle,fill=rust!25,draw=rust,thick,inner sep=2.0pt,label={[font=\scriptsize,text=rust]left:$p$}] (p) at (2.25,3.02) {};
\node[circle,fill=rust!25,draw=rust,thick,inner sep=2.0pt,label={[font=\scriptsize,text=rust]right:$q$}] (q) at (4.55,3.02) {};
\draw[line width=1.5pt,rust] (p)--(q);
\node[font=\scriptsize\bfseries,text=rust] at (3.40,3.30) {$pq\in M$ (scale $t$)};

\draw[dashed,thick,ink!70] (s4)--(t3);
\node[font=\scriptsize,text=ink!85,fill=white,inner sep=1pt] at (3.40,2.60) {$t x_e$};
\draw[dashed,thick,ink!70] (s2)--(t1);
\node[font=\scriptsize,text=ink!85,fill=white,inner sep=1pt] at (3.40,1.46) {$t x_{e'}$};
\draw[thin,ink!45] (p)--(s4) (q)--(t3);

\node[draw=ink!50,rounded corners=3pt,fill=ink!3,minimum width=6.30cm,align=center,font=\scriptsize,inner sep=4pt] at (3.40,0.32)
{Eliminate $B$: $h = t - b^\top B^{-1}c = t h_0$\\[1.5pt]
cross $(B^{-1})_{ij}\in t\Q[t][[x]] \Rightarrow L\in\Q[t][[x]] \Rightarrow v(\delta S)\ge 0$.};
\end{scope}

\begin{scope}[shift={(7.35,0)}]
\node[anchor=west,font=\bfseries\footnotesize,text=ink] at (0,4.10) {(b) Cancellation and the cycle test on $K_4$};

\node[circle,fill=ink!15,draw=ink,inner sep=1.5pt,font=\scriptsize] (v0) at (0.45,3.25) {$0$};
\node[circle,fill=ink!15,draw=ink,inner sep=1.5pt,font=\scriptsize] (v1) at (1.95,3.25) {$1$};
\node[circle,fill=ink!15,draw=ink,inner sep=1.5pt,font=\scriptsize] (v2) at (0.45,1.75) {$2$};
\node[circle,fill=ink!15,draw=ink,inner sep=1.5pt,font=\scriptsize] (v3) at (1.95,1.75) {$3$};

\draw[thick,jade] (v0)--node[above,font=\scriptsize]{$0$}(v1);
\draw[thick,jade] (v2)--node[below,font=\scriptsize]{$0$}(v3);
\draw[thick,jade] (v0)--node[left,font=\scriptsize]{$0$}(v2);
\draw[thick,jade] (v1)--node[right,font=\scriptsize]{$0$}(v3);
\draw[thick,rust,dashed] (v0)--(v3);
\draw[thick,rust,dashed] (v1)--(v2);
\node[font=\scriptsize,text=rust,fill=white,inner sep=1pt] at (1.20,2.50) {$w=1$};

\draw[->,thick,ink!70] (2.34,2.50)--(2.72,2.50);

\node[draw=rust!60,rounded corners=3pt,fill=rust!5,anchor=west,align=left,font=\scriptsize,inner sep=4.5pt] (trap) at (2.78,2.50)
{$M_1\!=\!\{01,23\}$ ($+1$, cost $0$)\\
$M_2\!=\!\{02,13\}$ ($-1$, cost $0$)\\
$M_3\!=\!\{03,12\}$ ($+1$, cost $2$)\\[2pt]
$\Pf T(z) = 1 - 1 + z^2 = z^2$\\
$\det T(z) = z^4$ selects $M_3$};

\node[draw=jade!70,rounded corners=3pt,fill=jade!6,minimum width=6.30cm,align=center,font=\scriptsize,inner sep=4pt] (cert) at (3.65,0.32)
{The two exchanges from $M_3$ both improve its cost.\\[1.5pt]
$\mu=-1$, $d=2$, multiplicity $2$. Reject $M_3$.};

\draw[->,thick,ink!75] (trap.south) -- (trap.south |- cert.north);
\end{scope}
\end{tikzpicture}
\caption{The cut calculation on the left rules out a negative power of $t$ in the normalized log determinant. On the right the cheapest two matchings cancel in the Pfaffian. Both contribute positively to the shortest minimum-mean coefficient at $M_3$.}\label{fig:overview}
\end{figure}

Two consequences drive the algorithms. First, the direction of a monomial of minimum mean is a nonnegative combination of minimum-mean exchanges. Its integral loads force at least one unit of total mass. Taking the shortest length then forces a single simple cycle, with coefficient one. Section~\ref{sec:nc2} evaluates the required coefficients by doubling the precision of two inverses together. Section~\ref{sec:proofs} uses them to certify a determinant candidate.

Second, at a unique optimum with gap $g$, each unit of load at a vertex costs at least $g$. Below twice the gap, only a single cycle can occur. At twice the gap a repeated pair is possible, but it forces the entire change vector to come from a particular family of first-gap matchings. Section~\ref{sec:parallel} constructs a tree on which each such matching crosses each subtree boundary at most twice. This is enough to find a witness and to subtract repeated-pair terms. Section~\ref{sec:lists} uses these single-optimum algorithms in parallel on spanning subgraphs whose families of perfect matchings are disjoint.

\section{A series supported in the matching cone}\label{sec:series}

Fix an undirected graph $G=(V,E)$ on an even number $n=2m$ of vertices and any perfect matching $M$ of $G$. Write $i^*$ for the $M$-mate of vertex $i\in V$, and let $J$ be the $n\times n$ symmetric permutation matrix with $J_{i,i^*}=1$ and all other entries zero, so $J^2 = I$. Assign to every off-matching edge $e=ij\notin M$ a commuting indeterminate $x_e = x_{ij} = x_{ji}$, and form the symmetric matrix $A$ with $A_{ij}=x_{ij}$ for $ij\in E\setminus M$ and $A_{ij}=0$ otherwise. Work in the formal power series ring $\Q[[x]]$ (graded by total degree in the variables $x_e$).

\begin{lemma}[Existence, uniqueness, integrality, and Catalan bound]\label{lem:series-exist}
There exists a unique diagonal formal power series matrix $D\in \Q[[x]]^{n\times n}$ with $D_0 = 0$ such that
\begin{equation}\label{eq:KFD}
K = J - A + D, \qquad F = K^{-1}, \qquad F_{ii} = 0 \quad (i\in V).
\end{equation}
Both $F$ and $D$ have integer coefficients. Writing $F_h, D_h$ for their homogeneous parts of degree $h$, we have $F_0 = J$, and for every $h\ge 1$,
\begin{equation}\label{eq:recurrence}
T_h = J A F_{h-1} - \sum_{b=1}^{h-1} J D_b F_{h-b}, \qquad
D_h(i,i) = T_h(i^*,i^*), \qquad F_h = T_h - J D_h J.
\end{equation}
Moreover, letting $\|P\|_1$ denote the sum of absolute values of coefficients of a polynomial $P\in \Z[x]$ and $\|X\|_\infty = \max_{i,j}\|X_{ij}\|_1$, we have for all $h\ge 1$,
\begin{equation}\label{eq:catalan-bound}
\max\bigl(\|F_h\|_\infty, \|D_h\|_\infty\bigr) \le B_h \le n^h 2^{h-1} C_{h-1} \le (8n)^h,
\end{equation}
where $B_0 = 1$, $B_h = n B_{h-1} + \sum_{b=1}^{h-1} B_b B_{h-b}$, and $C_k = \frac{1}{k+1}\binom{2k}{k}$ is the $k$-th Catalan number.
\end{lemma}

\begin{proof}
Multiplying $K F = I$ on the left by $J$ (using $J^2=I$) gives $F = J + J(A - D)F$. Equating homogeneous parts of degree $0$ gives $F_0 = J$, whose diagonal is zero since $i\ne i^*$. Equating homogeneous parts of degree $h\ge 1$ gives
\[
F_h = J A F_{h-1} - \sum_{b=1}^{h-1} J D_b F_{h-b} - J D_h J = T_h - J D_h J.
\]
Since $D_h$ is diagonal, $(J D_h J)_{ij} = \delta_{ij} D_h(i^*,i^*)$. Hence $F_h$ has zero diagonal if and only if $D_h(i^*,i^*) = T_h(i,i)$ for all $i\in V$, i.e., $D_h(i,i) = T_h(i^*,i^*)$, in which case $F_h$ is obtained from $T_h$ simply by erasing its diagonal entries. This establishes existence, uniqueness, and integrality of $D$ and $F$ by induction on $h$.

For the coefficient bound~\eqref{eq:catalan-bound}, left multiplication by $J$ permutes rows and preserves $\|\cdot\|_\infty$. Each row of $A$ has at most $n-2 < n$ nonzero entries, each a single monomial of $\ell_1$-norm $1$, so $\|J A F_{h-1}\|_\infty \le n \|F_{h-1}\|_\infty$. Each $D_b$ is diagonal, so $(J D_b F_{h-b})_{ij} = (D_b)_{i^*i^*}(F_{h-b})_{i^*j}$ has a single summand, giving $\|J D_b F_{h-b}\|_\infty \le \|D_b\|_\infty \|F_{h-b}\|_\infty$. Since erasing the diagonal or reading diagonal entries cannot increase $\|\cdot\|_\infty$, induction yields $\max(\|F_h\|_\infty, \|D_h\|_\infty) \le B_h$ for all $h\ge 0$.

Write $B_h = n^h a_h$ for $h\ge 1$. Then $a_1 = 1$ and $a_h = a_{h-1} + \sum_{b=1}^{h-1} a_b a_{h-b}$ for $h\ge 2$. We prove $a_h \le 2^{h-1} C_{h-1}$ by induction on $h$. The base $h=1$ holds with $a_1 = 1 = 2^0 C_0$. For $h\ge 2$, using the Catalan recurrence $\sum_{k=0}^{h-2} C_k C_{h-2-k} = C_{h-1}$ and the monotonicity $C_{h-2} \le C_{h-1}$,
\[
a_h \le 2^{h-2} C_{h-2} + \sum_{b=1}^{h-1} 2^{b-1} C_{b-1} \cdot 2^{h-b-1} C_{h-b-1}
= 2^{h-2} C_{h-2} + 2^{h-2} C_{h-1} \le 2^{h-1} C_{h-1}.
\]
Since $C_{h-1} = \frac{1}{h}\binom{2h-2}{h-1} \le 4^{h-1}$, we obtain $B_h \le n^h 2^{h-1} C_{h-1} \le n^h 8^{h-1} \le (8n)^h$.
\end{proof}

Define the scalar formal power series (with constant term zero)
\begin{equation}\label{eq:L-def}
L = -\tfrac{1}{2}\log\bigl(\det K / \det J\bigr) = \sum_{h\ge 1} L_h \in \Q[[x]].
\end{equation}
Differentiating $\log\det K$ with respect to $x_{ij}$ (for an unordered edge $ij\notin M$) using Jacobi's formula $\partial(\log\det K)/\partial x_{ij} = \operatorname{tr}(K^{-1} \partial K / \partial x_{ij}) = \operatorname{tr}(F \partial K / \partial x_{ij})$ yields
\begin{equation}\label{eq:hLh}
\frac{\partial L}{\partial x_{ij}} = F_{ij}, \qquad
h L_h = \sum_{ij\in E\setminus M} x_{ij} (F_{h-1})_{ij} \quad (h\ge 1).
\end{equation}
Indeed, $\partial(-A)/\partial x_{ij}$ has entries $-1$ at $(i,j)$ and $(j,i)$, contributing $-2 F_{ij}$ to the trace (by symmetry of $F$), which multiplied by $-\frac{1}{2}$ equals $F_{ij}$. The matrix $\partial D / \partial x_{ij}$ is diagonal and contributes $\sum_v F_{vv} (\partial D_{vv}/\partial x_{ij}) = 0$ because $F_{vv}=0$. Euler's homogeneous function identity then gives the second equation in~\eqref{eq:hLh}. In particular, $h L_h$ has integer coefficients for every $h\ge 1$.

\begin{lemma}[Support lemma: balance and tight odd cuts]\label{lem:support}
Let $x^u$ be any monomial with nonzero coefficient in $L$. For each vertex $i\in V$, define its load $\rho_i = \sum_{e\in E\setminus M:\, i\in e} u_e$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(Balance)} $\rho_i = \rho_{i^*}$ for every $i\in V$.
\item \textup{(Tight odd cuts)} Extend $u$ to a vector $v\in \Z^E$ by setting $v_e = u_e$ for $e\notin M$ and $v_{ii^*} = -\rho_i$ for $ii^*\in M$. Then for every odd vertex set $S\subseteq V$ crossed by exactly one edge of $M$,
\begin{equation}\label{eq:oddcut}
v(\delta S) := \sum_{e\in \delta S} v_e \ge 0.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), choose nonzero formal scalars $r_i$ satisfying $r_i r_{i^*} = 1$ for all $i\in V$, and form $R = \diag(r_1,\dots,r_n)$. Transforming $K$ to $R K R$ fixes $R J R = J$, sends $x_{ij} \mapsto r_i r_j x_{ij}$, preserves diagonal form of $R D R$, and maps $F = K^{-1}$ to $R^{-1} F R^{-1}$, which still has zero diagonal. By uniqueness in Lemma~\ref{lem:series-exist}, $R K(x) R$ is the solution matrix for the scaled variables, and $\det(R K R)/\det J = (\det R)^2 \det K / \det J = \det K / \det J$ since $\det R = \prod_{ii^*\in M} (r_i r_{i^*}) = 1$. Hence $L$ is invariant under $x_{ij}\mapsto r_i r_j x_{ij}$. Since the pair variables $r_i$ (one per matched pair) are algebraically independent, every monomial $x^u$ appearing in $L$ has $\rho_i - \rho_{i^*} = 0$.

For (2), fix an odd set $S\subseteq V$ with unique crossing matched edge $pq\in M$, where $p\in S$ and $q\notin S$. Introduce an indeterminate $t$ and work temporarily over the field $\Q(t)$. Scale every edge of $\delta S$ by $t$, \emph{including} the matched edge $pq$: specifically, replace $J_{pq}=J_{qp}=1$ by $t$ and $x_e$ by $t x_e$ for $e\in \delta S\setminus\{pq\}$, and solve again for the diagonal $D^{(t)}$ making $(K^{(t)})^{-1}$ have zero diagonal. Equivalently, substitute
\[
x_e \longmapsto t^{\one[e\in \delta S] - \one[p\in e]} x_e \qquad (e\in E\setminus M)
\]
into the original system~\eqref{eq:KFD}, then multiply row~$p$ and column~$p$ by $t$. This preserves the zero-diagonal-inverse condition and scales the $(p,q)$ and $(q,p)$ entries to $t$, so by uniqueness it produces the exact matrix $K^{(t)}$. For any balanced monomial $x^u$, the exponent of $t$ in $\prod_{e\notin M} (t^{\one[e\in\delta S]-\one[p\in e]} x_e)^{u_e}$ equals $\sum_{e\in\delta S\setminus M} u_e - \rho_p = v(\delta S)$. Moreover, $\det K^{(t)}(0) = t^2 \det J$, so dividing $\det K^{(t)}$ by $\det K^{(t)}(0)$ removes the factor $t^2$ from multiplying row and column~$p$ by $t$. Thus
\[
L^{(t)} := -\tfrac{1}{2}\log\bigl(\det K^{(t)} / \det K^{(t)}(0)\bigr)
= \sum_u \bigl([x^u]L\bigr) t^{v(\delta S)} x^u.
\]
It therefore suffices to prove that $L^{(t)} \in \Q[t][[x]]$ (only nonnegative powers of $t$ occur).

Partition $K^{(t)}$ by separating $\{p,q\}$ from $V' = V\setminus\{p,q\}$:
\[
K^{(t)} = \begin{pmatrix}
D^{(t)}_{pp} & t & b^\top \\
t & D^{(t)}_{qq} & c^\top \\
b & c & B
\end{pmatrix},
\]
where $B$ is the principal submatrix on $V'$ and $b,c$ are the off-diagonal attachment columns of $p,q$ (each of positive $x$-degree). Notice that $B(0)$ is the mate permutation matrix restricted to $V'$, which acts purely within $S\setminus\{p\}$ and within $\bar{S}\setminus\{q\}$. Eliminating $B$ gives the $2\times 2$ Schur complement
\[
\Sigma = \begin{pmatrix}
D^{(t)}_{pp} - b^\top B^{-1} b & h \\
h & D^{(t)}_{qq} - c^\top B^{-1} c
\end{pmatrix}, \qquad h = t - b^\top B^{-1} c.
\]
The top-left $2\times 2$ block of $(K^{(t)})^{-1}$ is $\Sigma^{-1}$. Since a $2\times 2$ invertible matrix has zero diagonal if and only if its inverse has zero diagonal, we must have
\[
D^{(t)}_{pp} = b^\top B^{-1} b, \qquad D^{(t)}_{qq} = c^\top B^{-1} c,
\]
whence $\Sigma^{-1} = \begin{pmatrix}0 & h^{-1}\\ h^{-1} & 0\end{pmatrix}$. By standard block matrix inversion, the bottom-right block of $(K^{(t)})^{-1}$ is $B^{-1} + B^{-1}\begin{pmatrix}b & c\end{pmatrix} \Sigma^{-1} \begin{pmatrix}b^\top \\ c^\top\end{pmatrix} B^{-1}$, so its zero-diagonal equations on $i\in V'$ read
\begin{equation}\label{eq:schur-diag}
(B^{-1})_{ii} + \frac{2 (B^{-1} b)_i (B^{-1} c)_i}{h} = 0 \qquad (i\in V').
\end{equation}
Treat the diagonal entries of $B$ momentarily as indeterminates of positive $x$-order. Since $B(0)$ is a block-diagonal involution preserving the two shores $S\setminus\{p\}$ and $\bar{S}\setminus\{q\}$, expanding $B^{-1} = (I - B(0)(B(0)-B))^{-1} B(0)$ shows that all entries of $B^{-1}$ lie in $\Q[t][[x]]$, and every cross-shore entry $(B^{-1})_{uv}$ ($u\in S\setminus\{p\}$, $v\in \bar{S}\setminus\{q\}$) is divisible by $t$ (it vanishes at $t=0$ when all crossing edges are deleted). Likewise, every entry of $b$ on $\bar{S}\setminus\{q\}$ is divisible by $t$ (since $p\in S$), and every entry of $c$ on $S\setminus\{p\}$ is divisible by $t$ (since $q\in\bar{S}$). Therefore:
\begin{itemize}
\item Every entry of $B^{-1}b$ on $\bar{S}\setminus\{q\}$ is divisible by $t$, and every entry of $B^{-1}c$ on $S\setminus\{p\}$ is divisible by $t$.
\item Consequently, $b^\top B^{-1} c$ is divisible by $t$ (every summand $b_u (B^{-1})_{uv} c_v$ crosses between $S\setminus\{p\}$ and $\bar{S}\setminus\{q\}$ at least once), so $h = t h_0$ where $h_0 \in \Q[t][[x]]$ has constant term $1$ in $x$.
\item For every $i\in V'$, one of $i\in S\setminus\{p\}$ or $i\in \bar{S}\setminus\{q\}$ holds, so at least one of $(B^{-1}b)_i$ and $(B^{-1}c)_i$ is divisible by $t$.
\end{itemize}
Dividing numerator and denominator in~\eqref{eq:schur-diag} by $t$, the second summand is a formal power series in $\Q[t][[x]]$ of $x$-order at least $2$ (since $b,c$ each have order at least $1$). At each $x$-degree $h\ge 1$, the degree-$h$ part of the unknown diagonal of $B$ enters $(B^{-1})_{ii}$ linearly through the invertible mate permutation $-B(0)$ on $V'$, and does not enter the second summand at degree $h$ because $b,c$ already consume at least two $x$-degrees. By induction on $h$, \eqref{eq:schur-diag} solves uniquely for the diagonal of $B$ over $\Q[t][[x]]$, and hence $D^{(t)}_{pp}=b^\top B^{-1}b$ and $D^{(t)}_{qq}=c^\top B^{-1}c$ also lie in $\Q[t][[x]]$.

Finally, $\det K^{(t)} = (\det\Sigma)(\det B) = -h^2 \det B = -t^2 h_0^2 \det B$. Since $\det K^{(t)}(0) = -t^2 \det B(0)$, we obtain
\[
\frac{\det K^{(t)}}{\det K^{(t)}(0)} = h_0^2 \frac{\det B}{\det B(0)} \in 1 + (x)\Q[t][[x]].
\]
Taking $-\frac{1}{2}\log$ yields $L^{(t)} \in \Q[t][[x]]$, proving~\eqref{eq:oddcut}. The argument remains valid verbatim if $S\setminus\{p\}$ or $\bar{S}\setminus\{q\}$ is empty.
\end{proof}

We now connect~\eqref{eq:oddcut} to the tangent cone of Edmonds' perfect matching polytope~\cite{edmonds65poly} and to the exact coefficient of simple alternating cycles. For completeness, we include the short self-contained proof of the polytope characterization.

\newpage
\begin{lemma}[Tangent-cone decomposition and unit simple-cycle coefficient]\label{lem:cone}
Let $M$ be any perfect matching of $G=(V,E)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every monomial $x^u$ with nonzero coefficient in $L$, its extended direction $v\in\Z^E$ from Lemma~\ref{lem:support} admits a nonnegative decomposition over simple $M$-alternating cycles $C$ of $G$:
\begin{equation}\label{eq:cone-decomp}
v = \sum_{N\ne M} \lambda_N (\chi_N - \chi_M) = \sum_{C} \gamma_C (\chi_{M\triangle C} - \chi_M),
\qquad \lambda_N \ge 0,\quad \gamma_C \ge 0,
\end{equation}
where $\chi_N\in\{0,1\}^E$ is the incidence vector of $N$, and for every vertex $i\in V$,
\begin{equation}\label{eq:load-sum}
\rho_i = \sum_{N:\, ii^*\notin N} \lambda_N = \sum_{C:\, ii^*\in C} \gamma_C.
\end{equation}
\item For every simple $M$-alternating cycle $C$ of $G$, the monomial $x^{C\setminus M} = \prod_{e\in C\setminus M} x_e$ has exact coefficient $+1$ in $L$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first recall the proof of Edmonds' characterization~\cite{edmonds65poly}: in any loopless multigraph on an even number of vertices, the polytope $\mathcal{P}$ of vectors $y\in\R_{\ge 0}^E$ satisfying $y(\delta(v))=1$ for all $v\in V$ and $y(\delta(S))\ge 1$ for every odd $S\subseteq V$ is the convex hull of incidence vectors of perfect matchings. Necessity holds by parity. For sufficiency, since $\mathcal{P}$ is bounded it is the convex hull of its extreme points. Let $y$ be an extreme point and induct on the even order $n$. Orders $n\in\{0,2\}$ are immediate. If some tight odd cut $S$ ($y(\delta S)=1$) has $|S|\ge 3$ and $|V\setminus S|\ge 3$, contract $S$ and $V\setminus S$ in turn (keeping edge identities across $\delta S$). Both contractions preserve the degree and odd-cut inequalities (since any odd cut in a contraction lifts to an odd cut in $G$), so by induction the projected vectors $y_1, y_2$ are convex combinations of perfect matchings on the two contractions with identical marginals on $\delta S$. Sampling the crossing edge $e\in\delta S$ according to its marginal $y_e$ and then independently sampling from the two conditional distributions given $e$ yields a convex combination of perfect matchings of $G$ whose marginal vector is $y$.

Suppose instead that no nontrivial odd cut is tight. Any nonzero degree-preserving perturbation supported on $E_+ = \{e : y_e > 0\}$ could be moved in both directions while staying in $\mathcal{P}$, contradicting extremality. Thus the unsigned vertex-edge incidence columns of $E_+$ are linearly independent. If $E_+$ has a degree-$1$ vertex, the degree equation forces its incident edge to have value $1$ and be isolated. Every component without a leaf has minimum degree at least $2$ and, by column independence, at most as many edges as vertices, so it is a cycle. An even cycle admits a nonzero alternating perturbation, and an odd cycle violates its own odd-cut inequality (which gives $0\ge 1$). Thus every component of $E_+$ is an isolated edge of weight $1$, so $y$ is a perfect matching.

Now let $x^u$ be a nonzero monomial of $L$ with extended vector $v$. By Lemma~\ref{lem:support}, $v(\delta(i)) = \rho_i - \rho_i = 0$ for every $i\in V$, $v_e = u_e \ge 0$ for all $e\notin M$, and $v(\delta S) \ge 0$ for every odd $S$ with $\chi_M(\delta S) = 1$. Since all remaining odd cuts have $\chi_M(\delta S) \ge 3$ and every $e\in M$ has $(\chi_M)_e = 1$, choosing $\varepsilon > 0$ sufficiently small makes $y = \chi_M + \varepsilon v \in \mathcal{P}$. Writing $y = \sum_N \alpha_N \chi_N$ with $\alpha_N \ge 0$ and $\sum_N \alpha_N = 1$, subtracting $\chi_M$, and setting $\lambda_N = \alpha_N / \varepsilon$ gives $v = \sum_{N\ne M} \lambda_N (\chi_N - \chi_M)$. For each $N\ne M$, the symmetric difference $N\triangle M$ decomposes into vertex-disjoint simple $M$-alternating cycles $C_1,\dots,C_t$, so $\chi_N - \chi_M = \sum_{r=1}^t (\chi_{M\triangle C_r} - \chi_M)$. Collecting weights $\gamma_C = \sum_{N:\, C\subseteq N\triangle M} \lambda_N$ yields~\eqref{eq:cone-decomp}. Evaluating the coordinate $ii^*\in M$ gives $-\rho_i = v_{ii^*} = -\sum_{N:\, ii^*\notin N} \lambda_N = -\sum_{C:\, ii^*\in C} \gamma_C$, proving~\eqref{eq:load-sum}.

For (2), fix any simple $M$-alternating cycle $C$ and set $x_e = 0$ for all $e\notin C\setminus M$. The graph reduces to the isolated even cycle $C$ together with isolated matched edges. Since $C$ is bipartite with $M\cap C$ joining the two color classes $U_1, U_2$, on the cycle block $J - A = \begin{pmatrix}0 & M_C\\ M_C^\top & 0\end{pmatrix}$ where $M_C$ is a $d\times d$ matrix ($d=|C\setminus M|$) with two nonzero diagonals: $1$ on the matched edges and $-x_e$ on $C\setminus M$. Its inverse is $\begin{pmatrix}0 & (M_C^\top)^{-1}\\ M_C^{-1} & 0\end{pmatrix}$, which already has zero diagonal. Hence $D=0$ is the unique solution. Moreover, $\det M_C = 1 - \prod_{e\in C\setminus M} x_e$ (the single cyclic permutation of length $d$ has sign $(-1)^{d-1}$ times $(-1)^d = -1$, up to an overall permutation sign matching $\det M_C(0)$), so $\det K / \det J = (\det M_C / \det M_C(0))^2 = \bigl(1 - \prod_{e\in C\setminus M} x_e\bigr)^2$. Taking $-\frac{1}{2}\log$ yields $-\log(1 - \prod_{e\in C\setminus M} x_e) = \sum_{r\ge 1} \frac{1}{r} \bigl(\prod_{e\in C\setminus M} x_e\bigr)^r$, whose coefficient at $r=1$ is $+1$.
\end{proof}

\begin{remark}[Cancellation away from the minimum]\label{rem:negative}
Even the four vertices of the introduction illustrate why the shortest length matters. Take $M=\{01,23\}$ and put $(a,b,c,d)=(x_{02},x_{03},x_{12},x_{13})$. By~\eqref{eq:recurrence},
\[
 D_2(1,1)=2cd,\quad (F_2)_{32}=ad+bc,\quad
 (F_3)_{02}=d(ad+bc)-2bcd=ad^2-bcd.
\]
Hence $[abcd]L=-1$ by differentiation. Even on a single four-cycle, with off-matching costs one and zero and matched costs zero, the specialization below gives $L=-\log(1-s^2z^2)$. The term $s^4z^4/2$ has the same mean as $s^2z^2$ but represents no matching. Adding two isolated matched pairs puts that term within the degree cutoff $m$. Section~\ref{sec:parallel} removes such repeated loads at twice the gap.
\end{remark}

\section{Division-free evaluation in \texorpdfstring{$\NC^2$}{NC2}}\label{sec:nc2}

For a graph $G=(V,E)$ of even order $n=2m$, signed edge costs $w\colon E\to\Z$ within a fixed polynomial envelope $|w(e)| \le W := (n+2)^c$ (for a fixed constant $c\ge 1$), and a perfect matching $M$, specialize the off-matching variables by
\begin{equation}\label{eq:spec}
x_{ij} = s z^{c_{ij}}, \qquad c_{ij} = 2 w(ij) - w(ii^*) - w(jj^*) \qquad (ij\in E\setminus M).
\end{equation}
For any balanced monomial $x^u$ (so $\rho_i = \rho_{i^*}$), the resulting exponent of $z$ is
\[
\sum_{ij\notin M} u_{ij} (2w(ij) - w(ii^*) - w(jj^*))
= 2 \sum_{ij\notin M} u_{ij} w(ij) - 2 \sum_{ii^*\in M} \rho_i w(ii^*) = 2\, w\cdot v,
\]
which is always an even integer. For $m\ge 1$ we compute $F \bmod s^m$ and $h L_h$ for $h=1,\dots,m$ over the ring
\[
R_H := (\Z / 2^b \Z)[z, z^{-1}][s] / (s^H), \qquad b := 100(n+2)^3,
\]
with $H \le m$ (the case $m=0$ is empty and bypassed immediately). Because $|c_{ij}| \le 4W$, we say a polynomial matrix $X = \sum_{d=0}^{H-1} X_d(z) s^d$ over $R_H$ is \emph{$4W$-degree-bounded} if every nonzero $z^j$ appearing in $X_d(z)$ satisfies $|j| \le 4dW$. Clearly, the product of two $4W$-degree-bounded matrices over $R_H$ remains $4W$-degree-bounded, so every intermediate polynomial entry has at most $H(8mW+1) = \poly(n)$ allocated signed $(s,z)$-slots. The circuit uses the input mate mask to select both matched costs in~\eqref{eq:spec}. Comparisons against all allocated slots place the input-dependent exponents in this fixed array.

\begin{proposition}[Simultaneous inverse maintenance in $\NC^2$]\label{prop:schulz}
Given $G, w, M$ on $n=2m$ vertices with signed costs bounded by a fixed polynomial envelope $W = (n+2)^c$, deterministic logspace-uniform $\NC^2$ circuits compute $F\bmod s^m \bmod 2^b$ and all signed integer coefficients of $h L_h \in \Z[z, z^{-1}]$ for $h=1,\dots,m$.
\end{proposition}

\begin{proof}
Bypass $m=0$ immediately (no terms to emit). For $m\ge 1$, we first note the cost of basic arithmetic over $R_H$. Adding $K = \poly(n)$ integers of $b = \poly(n)$ bits modulo $2^b$ takes Boolean depth $O(\log(Kb)) = O(\log n)$ via a carry-save addition tree followed by a carry-lookahead adder. Multiplying two $b$-bit integers modulo $2^b$ sums $b$ shifted partial products in depth $O(\log n)$. For two $4W$-degree-bounded $n\times n$ matrices $X,Y$ over $R_H$, all signed slots $|j|\le 4dW$ are allocated in advance, and each coefficient of $(XY)_{ij}$ at $(s^d, z^j)$ is a sum of at most $n \cdot H \cdot (8mW+1) = \poly(n)$ products of two $b$-bit integers modulo $2^b$. Evaluating all pairwise products in parallel and summing each coefficient via an iterated addition tree multiplies $X$ and $Y$ in Boolean depth $O(\log n)$ (logspace-uniform $\NC^1$).

Let $K(D) = J - A + D$, let $Q(D) = \diag(K(D)^{-1})$ as a column vector, and define the Jacobian matrix $U(F)_{ij} = -(F_{ij})^2$. Differentiating $K F = I$ with respect to $D_{jj}$ gives $\partial F / \partial D_{jj} = -F E_{jj} F$, whose $i$-th diagonal entry is $-F_{ij} F_{ji} = -(F_{ij})^2 = U(F)_{ij}$. At $s=0$, $F_0 = J$, so $U(F)_0 = -J$, which is unimodular over $\Z$ with $(-J)^2 = I$. Writing $E := U(F) + J \in s\Z[z^{\pm 1}][[s]]^{n\times n}$, we have $U(F) = -J + E = -J(I - J E)$ since $J^2 = I$. Because $F\in \Z[z^{\pm 1}][[s]]^{n\times n}$ by Lemma~\ref{lem:series-exist}, both $U(F)$ and
\[
U(F)^{-1} = -\bigl(I - J(U(F)+J)\bigr)^{-1} J = -\sum_{t=0}^{\infty} (J E)^t J
\]
have integer coefficients and are $4W$-degree-bounded.

For each intermediate threshold $r < m$, we maintain $(D^{(r)}, F^{(r)}, V^{(r)})$ satisfying
\begin{equation}\label{eq:sn-inv}
D^{(r)} \equiv D,\qquad F^{(r)} \equiv K(D)^{-1},\qquad V^{(r)} \equiv U(F)^{-1} \pmod{s^r}
\end{equation}
in the exact integer ring $\Z[z^{\pm 1}][[s]]$ (evaluated through the ring homomorphism modulo $2^b$), doubling $r$ from $1$ until reaching $H = m$ (at which terminal round Step~4 is omitted and only $D^{(m)}\equiv D$ and $F^{(m)}\equiv K(D)^{-1}\pmod{s^m}$ are produced). For $r=1$, initialize $D^{(1)} = 0$, $F^{(1)} = J$, and $V^{(1)} = -J$, which satisfy~\eqref{eq:sn-inv} modulo $s^1$ (if $m=1$, terminate immediately with $F^{(1)} = J$). Given $(D^{(r)}, F^{(r)}, V^{(r)})$ for $r < m$, zero-pad to $H = \min(m, 2r)$ and perform the following steps in $R_H$.
\begin{enumerate}[label=\textup{Step \arabic*.},leftmargin=4.2em]
\item Lift $F^{(r)}$ to $\widetilde{F} \gets F^{(r)}\bigl(2I - K(D^{(r)}) F^{(r)}\bigr) \pmod{s^H}$.
\item Form the residual column vector $q \gets \diag(\widetilde{F}) \pmod{s^H}$, set $\delta \gets -V^{(r)} q \pmod{s^H}$, and update $D^{(H)} \gets D^{(r)} + \diag(\delta) \pmod{s^H}$.
\item Lift $F^{(r)}$ to $F^{(H)} \gets F^{(r)}\bigl(2I - K(D^{(H)}) F^{(r)}\bigr) \pmod{s^H}$.
\item If $H < m$, form $U^{(H)}_{ij} \gets -(F^{(H)}_{ij})^2 \pmod{s^H}$ and lift $V^{(r)}$ to $V^{(H)} \gets V^{(r)}\bigl(2I - U^{(H)} V^{(r)}\bigr) \pmod{s^H}$.
\end{enumerate}

We verify the invariant modulo $s^H$ in $\Z[z^{\pm 1}][[s]]$ (valid whether or not $m$ is a power of two). Since $D^{(r)} \equiv D \pmod{s^r}$ and $F^{(r)} \equiv K(D)^{-1} \pmod{s^r}$, the error $E_K := I - K(D^{(r)}) F^{(r)}$ satisfies $E_K \equiv 0 \pmod{s^r}$, so $E_K^2 \equiv 0 \pmod{s^H}$. Hence
\[
K(D^{(r)}) \widetilde{F} = (I - E_K)(I + E_K) = I - E_K^2 \equiv I \pmod{s^H},
\]
so $\widetilde{F} \equiv K(D^{(r)})^{-1} \pmod{s^H}$. In particular, $\widetilde{F}$ is symmetric modulo $s^H$ (as the inverse of a symmetric matrix) and satisfies $\widetilde{F} \equiv F \pmod{s^r}$, whence $q = \diag(\widetilde{F}) \equiv \diag(F) = 0 \pmod{s^r}$. Writing $\Delta := D - D^{(r)} \equiv 0 \pmod{s^r}$ for the diagonal difference matrix and $\delta_{\mathrm{exact}} := \diag(\Delta)$ for its column vector of diagonal entries, we have $(\widetilde{F}\Delta)^2 \equiv 0 \pmod{s^H}$ and thus
\[
F = \bigl(K(D^{(r)}) + \Delta\bigr)^{-1} \equiv \bigl(I + \widetilde{F}\Delta\bigr)^{-1} \widetilde{F} \equiv \widetilde{F} - \widetilde{F}\Delta\widetilde{F} \pmod{s^H}.
\]
Taking the diagonal and using symmetry of $\widetilde{F}$ gives $0 \equiv q - \diag(\widetilde{F}\Delta\widetilde{F}) = q + U(\widetilde{F})\delta_{\mathrm{exact}} \pmod{s^H}$. Because $\widetilde{F}\equiv F\pmod{s^r}$, we have $U(\widetilde{F})\equiv U(F)\pmod{s^r}$, so $V^{(r)} U(\widetilde{F}) \equiv I \pmod{s^r}$. Since $\delta_{\mathrm{exact}}\equiv 0\pmod{s^r}$, multiplying $U(\widetilde{F})\delta_{\mathrm{exact}} \equiv -q \pmod{s^H}$ on the left by $V^{(r)}$ cancels the $O(s^r)$ error and yields $\delta_{\mathrm{exact}} \equiv -V^{(r)}q = \delta \pmod{s^H}$, proving $D^{(H)} \equiv D \pmod{s^H}$. Consequently $D^{(H)}\equiv D^{(r)}\pmod{s^r}$, so $I - K(D^{(H)})F^{(r)} \equiv 0\pmod{s^r}$, and Step~3 gives $K(D^{(H)})F^{(H)} \equiv I \pmod{s^H}$, i.e., $F^{(H)} \equiv K(D)^{-1} \pmod{s^H}$. Finally, whenever $H < m$, $U^{(H)}\equiv U(F)\pmod{s^H}$ implies $I - U^{(H)} V^{(r)} \equiv 0 \pmod{s^r}$, so Step~4 yields $V^{(H)} \equiv U(F)^{-1} \pmod{s^H}$.

Because reduction modulo $2^b$ is a ring homomorphism and all four steps use only ring additions, subtractions, and multiplications on $4W$-degree-bounded matrices, at termination ($H=m$) the computed matrix $F^{(m)}$ agrees identically modulo $2^b$ with the exact integer series $F \bmod s^m$. There are $\ceil{\log_2 m} = O(\log n)$ doubling rounds, each executing at most $6$ matrix multiplications plus entrywise squaring and matrix-vector products over $R_H$, so the total Boolean depth is $O(\log^2 n)$. Evaluating $h L_h = \sum_{ij\notin M} x_{ij} (F_{h-1})_{ij} \pmod{2^b}$ by~\eqref{eq:hLh} for each $h=1,\dots,m$ multiplies $x_{ij} = s z^{c_{ij}}$ against the degree-$(h-1)$ slice of $F^{(m)}$ outside the truncated ring $R_m$ (so the $h=m$ output is preserved rather than truncated modulo $s^m$), taking one additional depth-$O(\log n)$ iterated addition.

By Lemma~\ref{lem:series-exist}, every exact integer coefficient of $h L_h$ ($1\le h\le m$) has absolute value at most
\[
\binom{n}{2} \|F_{h-1}\|_\infty \le n^2 (8n)^{m-1} < 2^{100(n+2)^3 - 1} = 2^{b-1}
\]
for every even $n\ge 2$. Lifting each residue $r\in\{0,\dots,2^b-1\}$ to $r$ if $r < 2^{b-1}$ and $r - 2^b$ otherwise (depth $O(\log n)$) therefore recovers the exact signed integer coefficients of $h L_h$. All indexing, equality masks, and tree wiring depend only on $(n, W, b)$ and are generated in $O(\log(n+2))$ workspace.
\end{proof}

\begin{remark}
Recomputing both inverses by geometric series at each precision would cost another factor of $O(\log n)$ in depth. Maintaining the Jacobian inverse as well as the matrix inverse avoids this factor.
\end{remark}

We also record the two auxiliary $\NC^2$ primitives used in Section~\ref{sec:proofs}: the Schur/Berkowitz skew determinant over $(\Z/2^b\Z)[z]$ and self-contained exact fixed-point division.

\begin{proposition}[Determinants and exact division]\label{prop:det-div}
Both operations below admit deterministic logspace-uniform $\NC^2$ circuits.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Let $T$ be an $n\times n$ matrix ($n$ even) with entries in $\{0, \pm z^e : 0 \le e \le 2W\}$ where $W \le (n+2)^{O(1)}$. Then the exact integer polynomial $\det(T) \in \Z[z]$ is computable in deterministic logspace-uniform $\NC^2$.
\item Let $b = 100(n+2)^3$, let $1 \le d < 2^b$, and let $0 \le A < 2^{b-1}$ be an integer divisible by $d$. Then the exact integer quotient $A/d$ is computable in deterministic logspace-uniform $\NC^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), work modulo $2^b$ in $(\Z/2^b\Z)[z][u]/(u^{n+1})$. For each $k\in\{0,\dots,n-1\}$, partition the trailing principal submatrix $T[k..n-1]$ with top-left entry $a_k = T_{kk}$, off-diagonal vectors $b_k^\top, c_k$, and lower-right block $B_k = T[k+1..n-1]$. Eliminating the lower block yields the Schur identity~\cite{berkowitz84}
\[
\det(I - u T[k..n-1]) = \det(I - u B_k) \cdot f_k(u), \qquad
f_k(u) := 1 - u a_k - u^2 b_k^\top \sum_{j=0}^{n-2} u^j B_k^j c_k \pmod{u^{n+1}}.
\]
For each $k$ in parallel, compute $B_k^{2^0}, B_k^{2^1}, \dots, B_k^{2^{\floor{\log_2 n}}}$ by $\floor{\log_2 n}$ repeated matrix squarings over $(\Z/2^b\Z)[z]$ (each matrix product has depth $O(\log n)$ since $z$-degrees stay at most $2nW = \poly(n)$, giving depth $O(\log^2 n)$), form every $B_k^j$ ($0\le j\le n-2$) via a binary product tree of at most $\ceil{\log_2 n}$ factors (depth $O(\log n \log\log n)$), and evaluate $f_k(u)$. Multiplying $f_0(u)\cdots f_{n-1}(u) \bmod u^{n+1}$ in a balanced binary tree of depth $\ceil{\log_2 n}$ (depth $O(\log n)$ per bivariate product) gives $\det(I - uT) \bmod u^{n+1} \bmod 2^b$ in total depth $O(\log^2 n)$. For even $n$,
\[
[u^n]\det(I - uT) = (-1)^n \det(T) = \det(T).
\]
Every coefficient of $\det(T)$ has absolute value at most $n! < 2^{b-1}$, so signed lifting modulo $2^b$ recovers $\det(T)\in\Z[z]$ exactly.

For (2), let $k = \floor{\log_2 d} + 1$ so that $d' := d / 2^k \in [1/2, 1)$. Set precision $B := 2b + 8$ and $K := \ceil{\log_2(2b+4)} = O(\log n)$. Initialize $y_0 = 1$ (stored as the integer $2^B$) and iterate for $r = 0, \dots, K-1$ in fixed-point binary arithmetic with floor truncation to multiples of $2^{-B}$:
\[
\widehat{p}_r = \floor{2^B d' y_r}/2^B, \qquad
y_{r+1} = \floor{2^B y_r (2 - \widehat{p}_r)}/2^B.
\]
Put $\varepsilon_r = |1 - d' y_r|$. Initially $\varepsilon_0 = 1 - d' \le 1/2$. Whenever $\varepsilon_r \le 1/2$, we have $d' y_r \le 3/2$ and $y_r \le 3$, and writing $d' y_r - \widehat{p}_r = \eta_1 \in [0, 2^{-B}]$ and $y_r(2-\widehat{p}_r) - y_{r+1} = \eta_2 \in [0, 2^{-B}]$ yields
\[
\varepsilon_{r+1} = \bigl|(1 - d' y_r)^2 - d' y_r \eta_1 + d' \eta_2\bigr| \le \varepsilon_r^2 + 3\cdot 2^{-B}.
\]
By induction on $r$, $\varepsilon_r \le \max\bigl(\frac{4}{5}(5/8)^{2^r},\, 2^{-b-2}\bigr)$: indeed, if $\varepsilon_r \le 2^{-b-2}$ then $\varepsilon_{r+1} \le 2^{-2b-4} + 3\cdot 2^{-2b-8} < 2^{-b-2}$. If $\varepsilon_r > 2^{-b-2}$ then $3\cdot 2^{-2b-8} = \frac{3}{16}(2^{-b-2})^2 < \frac{1}{4}\varepsilon_r^2$, so $\varepsilon_{r+1} < \frac{5}{4}\varepsilon_r^2 \le \frac{4}{5}(5/8)^{2^{r+1}}$. At $r=K$, since $\log_2(8/5) > 1/2$, we have $(5/8)^{2^K} \le (5/8)^{2b+4} < 2^{-b-2}$, hence $\varepsilon_K \le 2^{-b-2}$. Thus
\[
\left|\frac{A y_K}{2^k} - \frac{A}{d}\right| = \frac{A}{d}\,\varepsilon_K \le A\cdot 2^{-b-2} < 2^{b-1}\cdot 2^{-b-2} = \frac{1}{8} < \frac{1}{2}.
\]
Rounding $A y_K / 2^k$ to the nearest integer recovers the exact quotient $A/d$. Each of the $K=O(\log n)$ rounds performs two $O(b)$-bit integer multiplications and bit shifts (depth $O(\log n)$), giving logspace-uniform $\NC^2$.
\end{proof}

\section{Signed cycles and weighted uniqueness}\label{sec:proofs}

\subsection{Selecting the minimum mean and breaking ties}

Let $G=(V,E)$ be a graph on $n=2m$ vertices with signed integer edge costs $w\colon E\to\Z$ and supplied perfect matching $M$. If $n=0$, immediately report that no $M$-alternating cycle exists and that $M=\varnothing$ is uniquely optimal. Otherwise run Proposition~\ref{prop:schulz} to obtain the exact signed integer coefficients $c_{h,j} := [z^j](h L_h) \in \Z$ for all $1\le h\le m$ and $|j|\le 4mW$.

Test nonzeroness directly on the signed lifted integers $c_{h,j}$ (in $\NC^1$ via an OR-tree over the $b$ bits of each coefficient), forming the set of active index pairs
\[
\mathcal{I} := \bigl\{(h,j) : 1 \le h \le m,\; |j|\le 4mW,\; c_{h,j} \ne 0\bigr\}.
\]
If $\mathcal{I} = \varnothing$, report that $G$ has no $M$-alternating cycle (so $M$ is the unique perfect matching and is uniquely optimal). Otherwise every $(h,j)\in\mathcal{I}$ has even $j$ since $j=2w\cdot v$. Find the unique pair $(d,j^*)\in\mathcal I$ with lexicographically minimum key
\begin{equation}\label{eq:lexmin}
\left(\frac{j}{2h},\; h\right).
\end{equation}
Comparing any two pairs $(h_1, j_1), (h_2, j_2)\in\mathcal{I}$ uses exact integer cross-multiplication $j_1 h_2 \lessgtr j_2 h_1$ (breaking ties by $h_1 < h_2$), which takes depth $O(\log n)$ for all pairs in parallel. Selecting the pair that wins all comparisons gives $(d, j^*)$ in $\NC^1$. Set $\mu = j^*/(2d)$ and apply the exact $\NC^2$ division of Proposition~\ref{prop:det-div}(2) to the positive integer $c_{d,j^*}$ divided by $d$, returning $(\mu, d, c_{d,j^*}/d)$.

\begin{proof}[Proof of correctness for Theorem~\ref{thm:minmean}(1)--(2)]
Suppose first that $G$ has no $M$-alternating cycle. Then $M$ is the sole perfect matching, so the tangent cone in Lemma~\ref{lem:cone}(1) is $\{0\}$. Because every monomial of $L$ has degree $h\ge 1$ (so $v\ne 0$), no nonzero monomial can appear, giving $L\equiv 0$ and $\mathcal{I}=\varnothing$.

Now suppose $G$ admits at least one $M$-alternating cycle, and let $(\mu_0, d_0)$ be the lexicographic minimum of $(b(C)/d(C), d(C))$ over all simple $M$-alternating cycles $C$ of $G$, attained by $r_0 \ge 1$ unoriented simple cycles. Consider any monomial $x^u$ with nonzero coefficient in $L$ of $s$-degree $h = \sum_{e\notin M} u_e \ge 1$ and $z$-exponent $j = 2 w\cdot v$. Applying the decomposition~\eqref{eq:cone-decomp}--\eqref{eq:load-sum} of Lemma~\ref{lem:cone}(1) with $\gamma_C \ge 0$, we have
\[
h = \sum_{e\notin M} u_e = \sum_{C} \gamma_C d(C), \qquad
\frac{j}{2} = w\cdot v = \sum_{C} \gamma_C b(C), \qquad
\sum_{C} \gamma_C \ge \max_{i\in V} \rho_i \ge 1,
\]
where the last inequality holds because $h\ge 1$ forces some vertex load $\rho_i$ (a positive integer) to be at least $1$. Consequently,
\[
\frac{j}{2h} = \frac{\sum_C \gamma_C b(C)}{\sum_C \gamma_C d(C)}
= \frac{\sum_C \gamma_C d(C)\cdot \bigl(b(C)/d(C)\bigr)}{\sum_C \gamma_C d(C)} \ge \mu_0.
\]
Equality $j/(2h) = \mu_0$ holds if and only if every cycle $C$ with $\gamma_C > 0$ has $b(C)/d(C) = \mu_0$, and therefore has $d(C) \ge d_0$. In that case,
\[
h = \sum_C \gamma_C d(C) \ge d_0 \sum_C \gamma_C \ge d_0 \max_{i\in V} \rho_i \ge d_0.
\]
Thus every monomial contributing to $\mathcal{I}$ satisfies $(j/(2h), h) \ge_{\mathrm{lex}} (\mu_0, d_0)$, and equality $(j/(2h), h) = (\mu_0, d_0)$ forces $\max_{i\in V} \rho_i = 1$ and $h = d_0$. Since every load $\rho_i$ is in $\{0,1\}$, the support of $x^u$ together with the matched edges of load $1$ is a vertex-disjoint union of simple $M$-alternating cycles $C_1,\dots,C_t$ with $\sum_{q=1}^t d(C_q) = h = d_0$ and $\sum_{q=1}^t b(C_q) = j/2 = \mu_0 d_0$. By the same averaging argument, each $C_q$ has mean at least $\mu_0$, forcing every $C_q$ to have mean $\mu_0$ and hence $d(C_q)\ge d_0$. Therefore $t=1$, and $x^u = x^{C\setminus M}$ for a single shortest minimum-mean simple cycle $C$ attaining $(\mu_0, d_0)$.

By Lemma~\ref{lem:cone}(2), every such cycle $C$ contributes $+1$ to $L_{d_0}$ and hence $+d_0$ to $d_0 L_{d_0}$ at $z^{2\mu_0 d_0}$. Since no other monomial has $(j/(2h), h) \le_{\mathrm{lex}} (\mu_0, d_0)$, there is zero cancellation at $(d_0, 2\mu_0 d_0)$: we have $c_{d_0, 2\mu_0 d_0} = d_0 r_0 > 0$, so $(d_0, 2\mu_0 d_0)\in\mathcal{I}$ is the unique lexicographic minimum in~\eqref{eq:lexmin}. Thus $(\mu, d) = (\mu_0, d_0)$ and $c_{d,j^*}/d = r_0$.

For Part~(2), every perfect matching $N\ne M$ differs from $M$ by a nonempty disjoint union of simple $M$-alternating cycles $C_1,\dots,C_t$, with $w(N)-w(M) = \sum_{q=1}^t b(C_q)$. When a cycle exists, a strictly cheaper matching exists exactly when $\mu<0$, and a second matching of cost at most $w(M)$ exists exactly when $\mu\le0$. With no cycle, $M$ is the only perfect matching. Combining Propositions~\ref{prop:schulz} and~\ref{prop:det-div}(2) places Parts~(1) and~(2) in logspace-uniform $\NC^2$.
\end{proof}

\subsection{Extracting and certifying the candidate}

\begin{proof}[Proof of Theorem~\ref{thm:unique}]
Use the extraction strategy of Hoang, Mahajan and Thierauf~\cite[Section~4]{hmt06} with the skew matrix of a general graph. The candidate test will be applied only after checking the matching constraints.

Reject if $n$ is odd. For $n=0$ accept and return $M=\varnothing$. If $n\ge 2$ and $E=\varnothing$, reject before shifting costs.

Now assume $n\ge 2$ is even and $E\ne\varnothing$. Let $w_{\min} = \min_{e\in E} w(e)$ (computed in $\NC^1$) and define shifted nonnegative edge weights $\widetilde{w}(e) = w(e) - w_{\min} \in [0, 2W]$ (using the \emph{same} shift $w_{\min}$ across all deletions below). Construct the $n\times n$ skew-symmetric polynomial matrix $T$ over $\Z[z]$ with $T_{uv} = z^{\widetilde{w}(uv)}$ and $T_{vu} = -z^{\widetilde{w}(uv)}$ for $uv\in E$ with $u < v$, and $T_{uv}=0$ otherwise. For every $e\in E$, let $T^{(e)}$ denote the same matrix with edge $e$ deleted (keeping the same shift $w_{\min}$). Using Proposition~\ref{prop:det-div}(1) in parallel, compute the exact polynomials $P(z) = \det(T)$ and $P_e(z) = \det(T^{(e)})$ for all $e\in E$ in logspace-uniform $\NC^2$.

If $P(z) \equiv 0$, reject. Otherwise let $d_{\min}$ be the smallest exponent with nonzero coefficient in $P(z)$. If $[z^{d_{\min}}] P(z) \ne 1$, reject. Otherwise form the candidate edge set
\[
M := \bigl\{e\in E : [z^{d_{\min}}] P_e(z) = 0\bigr\}.
\]
Check in $\NC^1$ whether $M$ is a valid perfect matching of $G$ ($|M| = n/2$ and every vertex has degree $1$ in $M$). If not, reject. Finally, run Theorem~\ref{thm:minmean}(2) on $(G, w, M)$ in $\NC^2$: accept and return $M$ if and only if $M$ is certified to be the unique minimum-cost perfect matching (i.e., either no $M$-alternating cycle exists or $\mu > 0$).

To prove correctness, expand the determinant as
\[
\det(T) = \sum_{\pi\in S_n} \operatorname{sgn}(\pi)\prod_{i=1}^n T_{i,\pi(i)}.
\]
Since $T_{ii}=0$, every permutation with a fixed point contributes $0$ directly. Any remaining permutation $\pi$ containing an odd cycle (of length $\ge 3$) cancels identically with the permutation $\pi'$ obtained by reversing the odd cycle containing the least vertex among its odd cycles (reversing an odd cycle preserves $\operatorname{sgn}(\pi)$ and negates an odd number of skew entries). Every surviving permutation decomposes into even cycles and transpositions, and hence splits into an ordered pair $(M_1, M_2)$ of perfect matchings of $G$ (each transposition taken in both matchings), contributing a term of $z$-degree $\widetilde{w}(M_1) + \widetilde{w}(M_2)$. Equivalently, by Cayley's identity $\det(T) = \Pf(T)^2$.
\begin{itemize}
\item \emph{Completeness.} Suppose $G$ has a unique minimum-cost perfect matching $M^*$. Under the shifted weights $\widetilde{w}$, $M^*$ remains the unique minimizer (shifting every edge by $-w_{\min}$ shifts every perfect matching by $-m w_{\min}$). Thus the unique pair of perfect matchings achieving the minimum sum $2\widetilde{w}(M^*)$ is $(M^*, M^*)$, which arises from the single involution $\pi_{M^*}$ of transpositions of $M^*$. Its sign is $(-1)^m$ and its skew product is $(-1)^m z^{2\widetilde{w}(M^*)}$, giving $[z^{2\widetilde{w}(M^*)}] P(z) = +1$ and $d_{\min} = 2\widetilde{w}(M^*)$. Deleting any edge $e\in M^*$ removes $M^*$ so $[z^{d_{\min}}] P_e(z) = 0$, whereas deleting $e\notin M^*$ leaves $M^*$ intact so $[z^{d_{\min}}] P_e(z) = 1$. Hence candidate extraction recovers $M = M^*$ exactly, and Theorem~\ref{thm:minmean}(2) accepts $M^*$.
\item \emph{Soundness.} Suppose $G$ does not have a unique minimum-cost perfect matching. Even if opposite-Pfaffian-sign cancellation among cheaper matchings causes $P(z)$ to have leading coefficient $+1$ at some suboptimal degree $d_{\min}$ and deletion determinants happen to extract a valid perfect matching $M$ (as in Figure~\ref{fig:overview}(b)), Theorem~\ref{thm:minmean}(2) runs unconditionally on $(G,w,M)$ with no promise. Because $M$ is not the unique minimum-cost perfect matching, there exists a matching $N\ne M$ with $w(N)\le w(M)$, whence at least one cycle $C$ of $N\triangle M$ has $b(C)\le 0$, giving $\mu \le 0$. Theorem~\ref{thm:minmean}(2) therefore rejects $M$.
\end{itemize}
Every step runs in deterministic logspace-uniform $\NC^2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:uniquepm}]
For unweighted uniqueness apply Theorem~\ref{thm:unique} with all costs zero.

For $\mathrm{MixCorr}$ we use the graph encoding of Nguy\~{\^e}n~\cite[Definitions~2.6 and~3.2]{nguyen20}. Check incidence, link labels and the local degree rules, and reject the empty structure. On an unrestricted directed input also check acyclicity by Boolean transitive closure in $\NC^2$, starting with paths of positive length. Add missing conclusion edges and apply the local RB-graph translation~\cite[Definition~3.5, Corollary~3.7 and Theorem~4.5]{nguyen20}. Each directed edge gives a matched pair of incidence vertices. The link at each end supplies the prescribed local nonmatching edges. Input positions give fixed slots for this $\AC^0$ translation, with unused pairs isolated. The resulting designated matching is unique exactly when the structure is correct. Apply Theorem~\ref{thm:minmean}(2) at zero costs.
\end{proof}

\subsection{Reweighting reduction for cycle search}\label{sec:reweight}

To reduce Theorem~\ref{thm:minmean}(3) to first-gap matching search (Theorem~\ref{thm:firstgap}(2)), suppose Theorem~\ref{thm:minmean}(1) returns finite $(\mu, d)$ on $(G, w, M)$ with $\mu = b^*/d$ where $b^* := j^*/2 \in \Z$ (obtained from the even integer $j^*$ by a $1$-bit shift). Define polynomially bounded integer edge costs
\begin{equation}\label{eq:reweight}
w'(e) := n d\, w(e) + (1 - n b^*)\, \one[e\notin M] \qquad (e\in E).
\end{equation}
On any simple $M$-alternating cycle $C$ of pair length $d(C)$ and original cost change $b(C)$, the new cost change is
\[
w'(C\setminus M) - w'(C\cap M) = n\bigl(d\, b(C) - b^* d(C)\bigr) + d(C).
\]
Since $b(C)/d(C) \ge \mu = b^*/d$, the integer $d\, b(C) - b^* d(C)$ is nonnegative. If $b(C)/d(C) > \mu$, then $d\, b(C) - b^* d(C) \ge 1$, giving cost change at least $n + d(C) > m \ge d$. If $b(C)/d(C) = \mu$, the cost change equals $d(C) \ge d$, with equality if and only if $d(C) = d$. Since every perfect matching $N\ne M$ decomposes into $t\ge 1$ vertex-disjoint simple $M$-alternating cycles, we conclude:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $M$ is the \emph{unique} minimum-cost perfect matching of $(G, w')$;
\item the first positive gap under $w'$ is exactly $g' = d$;
\item a perfect matching $N$ attains cost $w'(M) + d$ if and only if $N = M\triangle C$ for a single shortest minimum-mean simple $M$-alternating cycle $C$ attaining $(\mu, d)$ under $w$.
\end{enumerate}
Moreover, $\max_e |w'(e)| \le n m W + 1 + 2 n m W = \poly(n)$. Thus Theorem~\ref{thm:firstgap}(2) applied to $(G, w')$ immediately yields Theorem~\ref{thm:minmean}(3).

\section{First-gap search and the closed endpoint}\label{sec:parallel}

In this section we prove Theorem~\ref{thm:firstgap} (and hence Theorem~\ref{thm:minmean}(3)). Throughout, $G=(V,E)$ has $n=2m$ vertices, signed integer edge costs $w\colon E\to\Z$ within a fixed polynomial envelope $W=(n+2)^c$, and a unique minimum-cost perfect matching $M$ of cost $a_0 = w(M)$ (already certified in $\NC^2$ by Theorem~\ref{thm:unique}). Let $g = \min_{N\ne M}(w(N)-a_0)$, with $\min\varnothing=\infty$ when $M$ is the sole perfect matching.

\paragraph{Counting below twice the gap.}
Form $\mathcal I$ as in Section~\ref{sec:proofs}. There is one matching at $a_0$. If $\mathcal I$ is empty, $M$ is the sole perfect matching and we return the indicated singleton table. Otherwise the gap is finite. For every nonzero monomial in $L$, Lemma~\ref{lem:cone} gives
\begin{equation}\label{eq:gap-bound}
w\cdot v = \sum_{N\ne M} \lambda_N (w(N) - a_0) \ge g \sum_{N\ne M} \lambda_N \ge g \max_{i\in V} \rho_i.
\end{equation}
In particular $j=2w\cdot v\ge 2g$. Every matching of excess $g$ is obtained by flipping one cycle, since each cycle costs at least $g$. Conversely, below excess $2g$,~\eqref{eq:gap-bound} permits only loads zero and one. Balance then gives disjoint alternating cycles, and the cost bound permits just one. Every such cycle occurs with coefficient one and degree at most $m$. Thus
\[
 2g=\min_{(h,j)\in\mathcal I}j,\qquad
 \#\{N:w(N)=k\}=\sum_{h=1}^m[z^{2(k-a_0)}]L_h
 \quad (a_0<k<a_0+2g).
\]
All matching counts in this paper range over perfect matchings. Coefficients outside allocated degree bounds are zero. Compute $m!L_h$ from $hL_h$ by multiplying by $\prod_{1\le i\le m,\ i\ne h} i$. Use balanced product trees and sum modulo $2^b$. Mask to the stated range before lifting and dividing by $m!$ using Proposition~\ref{prop:det-div}(2). Here $m!\,n!<2^{b-1}$ bounds the scaled count. This proves part (1) in $\NC^2$.

\paragraph{Why one pair suffices at the endpoint.}
At excess $2g$ a nonmatching term may use a pair twice. Equality must then hold throughout~\eqref{eq:gap-bound}. All matchings of positive mass have excess $g$ and omit that pair. We construct a tree for this restricted family first, then use the tree both for search and for removing the unwanted terms. No decomposition of an individual monomial needs to be computed.

It remains to prove Part~(2) in $\NC^3$ for finite $g$. Fix a total order on the matched pairs $p\in M$, and for each $p\in M$ define
\begin{equation}\label{eq:Np}
\calN_p := \{N : w(N) = a_0 + g,\; p\notin N\}.
\end{equation}
Raising the cost of $p$ by $g$ exposes a face $\mathcal F_p$ with vertices $\{M\}\cup\calN_p$. Only $M$ uses $p$. Each other vertex differs from $M$ by one alternating cycle through $p$. Write $x$ for the uniform average of the incidence vectors of these vertices.

All required marginals can be computed before doing any contractions. For $S\subseteq M$ and $D\subseteq E\setminus M$, let $C(S,D)$ count the matchings of original cost $a_0+g$ keeping $S$ and avoiding $D$. Delete $D$ and all off-matching edges incident to endpoints of $S$. This keeps $M$ and cannot decrease the gap, so part (1) supplies the count, using zero if there is no such cost. In particular
\[
 \begin{aligned}
 |\calN_p| &= C(\varnothing,\varnothing)-C(\{p\},\varnothing),\\
 (1+|\calN_p|)x_q &=1+C(\{q\},\varnothing)-C(\{p,q\},\varnothing)\quad(q\in M),\\
 (1+|\calN_p|)x_e &= |\calN_p|-C(\varnothing,\{e\})+C(\{p\},\{e\})\quad(e\notin M).
 \end{aligned}
\]
These are polynomially many parallel calls on the original vertex set. In the flow calculations we keep the common denominator implicit.

\subsection{Orientation minors and parallel tight-cut decomposition}\label{sec:tightcut}

To split $\mathcal{F}_p$ along tight odd cuts in parallel without running a sequential max-flow algorithm, we extract an explicit unit flow directly from $2\times 2$ minors of $F$.

\begin{lemma}[Orientation minor identity]\label{lem:minor}
Fix an ordered matched edge $r=(a,b)\in M$ and an ordered off-matching edge $e=(i,j)\in E\setminus M$. Consider the formal series
\begin{equation}\label{eq:minor}
\Phi_{r,e} := x_e (F_{ai} F_{bj} - F_{aj} F_{bi}) \in \Z[[x]].
\end{equation}
Every nonzero monomial $x^u$ of $\Phi_{r,e}$ is balanced and obeys $v(\delta S)\ge 0$ for every tight odd cut $S$ at $M$. Under the specialization~\eqref{eq:spec} at $z$-exponent $2g$, the coefficient of $s^h z^{2g}$ summed over $1\le h\le m$ counts every matching $N$ of cost $a_0 + g$ with $r\notin N$ and $e\in N$ with weight $+1$ if the traversal of the alternating cycle $N\triangle M$ starting along $a\to b$ traverses $e$ in direction $i\to j$, and $-1$ if it traverses $j\to i$.
\end{lemma}

\begin{proof}
Under the pair scaling $R=\diag(r_v)$ ($r_v r_{v^*}=1$) of Lemma~\ref{lem:support}, $F_{uv}\mapsto r_u^{-1} r_v^{-1} F_{uv}$ and $x_{ij}\mapsto r_i r_j x_{ij}$. Since $r_a r_b = 1$, $\Phi_{r,e}$ is invariant, proving balance.

For any tight odd cut $S$ with unique crossing matched edge $pq\in M$ ($p\in S$, $q\notin S$), apply the $t$-scaling of Lemma~\ref{lem:support} and include the scaled factor $t^{\one[r\in\delta S]}$ for $r$ (originally $1$). The row/column scaling by $t$ at $p$ then cancels out of the scaled expression $\Phi^{(t)}_{r,e} = t^{\one[r\in\delta S]} (t^{\one[e\in\delta S]} x_e)\bigl(F^{(t)}_{ai} F^{(t)}_{bj} - F^{(t)}_{aj} F^{(t)}_{bi}\bigr)$, so $[x^u]\Phi^{(t)}_{r,e} = t^{v(\delta S)} [x^u]\Phi_{r,e}$. We prove $\Phi^{(t)}_{r,e} \in \Q[t][[x]]$. Recall from the block inversion of $K^{(t)}$ in Lemma~\ref{lem:support} that
\[
F^{(t)} = \begin{pmatrix} 0 & 0 \\ 0 & B^{-1} \end{pmatrix} + \frac{1}{h}\bigl(w_p w_q^\top + w_q w_p^\top\bigr),
\]
where $h = t h_0$ with $h_0|_{x=0}=1$ (so $h_0|_{t=0}\in 1 + x\Q[[x]]$ is invertible in $\Q[[x]]$), $w_p = (1, 0, -(B^{-1}b)^\top)^\top$, and $w_q = (0, 1, -(B^{-1}c)^\top)^\top$. At $t=0$, $w_p|_{t=0}$ is supported entirely in $S$ and $w_q|_{t=0}$ entirely in $\bar{S}$, while $B^{-1} \in \Q[t][[x]]$. Thus entries of $F^{(t)}$ within the same shore have no pole at $t=0$, and entries crossing between $S$ and $\bar{S}$ have at most a simple pole $1/t$, whose residue matrix $(h_0|_{t=0})^{-1}\bigl((w_p|_{t=0})(w_q|_{t=0})^\top + (w_q|_{t=0})(w_p|_{t=0})^\top\bigr)$ has \emph{rank at most $1$} from $S$ to $\bar{S}$ and rank at most $1$ from $\bar{S}$ to $S$. Moreover, sending $t\mapsto -t$ conjugates $K^{(t)}$ by the diagonal sign matrix negating $S$ and fixing $\bar{S}$. By uniqueness of $D^{(t)}$, every within-shore entry of $F^{(t)}$ is an \emph{even} Laurent series in $t$, and every cross-shore entry is \emph{odd} in $t$. Checking all placements of $r$ and $e$:
\begin{itemize}
\item If $r,e$ lie inside the same shore, all four entries $F^{(t)}_{ai}, F^{(t)}_{bj}, F^{(t)}_{aj}, F^{(t)}_{bi}$ are regular at $t=0$.
\item If $r,e$ lie internally on opposite shores, all four entries cross the cut, so the $2\times 2$ minor $F^{(t)}_{ai} F^{(t)}_{bj} - F^{(t)}_{aj} F^{(t)}_{bi}$ is an \emph{even} Laurent series in $t$ whose $t^{-2}$ coefficient vanishes because the $t^{-1}$ cross-shore residue has rank at most $1$. Hence the $t^{-1}$ coefficient also vanishes by parity, leaving a regular series in $\Q[t][[x]]$.
\item If exactly one of $r,e$ crosses $\delta S$, each product contains one cross-shore entry (pole $\le t^{-1}$) and one same-shore entry (regular), while the crossing edge supplies a factor $t$, cancelling the pole.
\item If both $r$ and $e$ cross $\delta S$, the two edge factors supply $t^2$, cancelling any $t^{-2}$ pole.
\end{itemize}
Thus $\Phi^{(t)}_{r,e}\in\Q[t][[x]]$, proving $v(\delta S)\ge 0$ for every tight odd cut $S$.

The proof of Lemma~\ref{lem:cone}(1) now applies to these balanced directions. At excess $g$ every contributing monomial is a single cycle $C$ using $e$. Set every other off-cycle variable to zero. If $r$ is absent from $C$, it is isolated and the minor is zero. Otherwise $D=0$ on this bipartite specialization. In $F=(I-JA)^{-1}J$ a walk starts and ends with a matched step. The explicit factor $x_e$ precludes using $e$ again. If the traversal beginning with $a\to b$ uses $i\to j$, the path $C-e$ gives two walks, one from $a$ to $i$ beginning with $ab$, the other from $b$ to $j$ beginning with $ba$. They share the matched edge $r$ and partition the off-matching edges other than $e$. Each walk is forced since a cycle vertex has just one edge of each kind. A walk consisting of $r$ alone is allowed. This gives coefficient one in the first product and zero in the second. Reversing the orientation of $e$ interchanges the products.
\end{proof}

Subtract the gap coefficient with all off-matching edges at $p$ set to zero to restrict the signed sum to $\calN_p$. If $e$ is incident to $p$ the subtracted term is zero. Compute the minor through degree $m$ by retaining $F$ through degree $m-1$ and applying the external factor $x_e$ last. Before summing over degrees, the coefficient magnitude is at most $2m(8n)^{m-1}$ by Lemma~\ref{lem:series-exist}. Thus even the difference of the two sums lifts exactly with the same $b$ bits.

Fix $p$ with $\calN_p\ne\varnothing$. Set aside the isolated matched pairs unchanged throughout this family. The remaining positive support is connected since every changed pair lies on a cycle through $p$. A piece has an exterior vertex (initially one endpoint of $p$) and its incident labelled matched edge. We retain edge labels, including parallel edges, in every quotient.

\paragraph{The residual digraph.}
For each surviving matched edge $r=(a,b)$ identify the endpoints of every other matched edge, keeping $a,b$ separate and discarding loops. A matching retaining $r$ sends one unit directly from $b$ to $a$ along $r$. A matching changing $r$ sends one unit along the rest of its oriented cycle after the identifications. Averaging over the original face gives a feasible unit flow. Its direct value is $x_r$, including the mass of \emph{all} matchings retaining $r$. For every surviving off-matching label its value is the restricted signed sum from Lemma~\ref{lem:minor} divided by $1+|\calN_p|$. Each magnitude is at most the corresponding capacity. Lemma~\ref{lem:face-glue} below justifies reusing these values after contraction. No further cycle enumeration is involved.

For each oriented copy $i\to j$ include a residual arc if its signed flow is strictly below its capacity. A shore containing $b$ but not $a$ in this quotient has net outward flow one. Its capacity is one exactly when every outward edge is saturated, equivalently when no residual arc leaves. It lifts to an odd shore since it separates just one matched pair. Reverse the flow for the other orientation. Every odd cut tight at $x$ splits exactly one matched pair, because $M$ has positive mass and every matching crosses the cut at least once. The same holds for projected marginals. These tests therefore cover all tight odd cuts.

\paragraph{Choosing the shores.} Let $N$ be the order of the current piece. Reflexive reachability in the residual digraph is computed in $\NC^2$ via $\ceil{\log_2 N}$ Boolean matrix squarings. Crucially, for all shore-size tests below, measure $|S|$ in the \emph{current piece before non-$r$ pair identification}---equivalently, weight each identified non-$r$ matched pair by $2$ and each terminal $a,b$ by $1$ (never counting identified pairs as singletons or using parent pre-contraction sizes). Call a nontrivial tight shore $S$ ($3\le |S|\le N-3$) \emph{balanced} if $N/4 \le |S| \le 3N/4$, and \emph{small} if $|S| < N/4$. For $N\le 6$, split any remaining nontrivial tight odd cut (necessarily of size $3$) directly by constant-size enumeration until no nontrivial tight odd cut remains. Otherwise, for each $r$ and both orientations $(s,t)\in\{(b,a),(a,b)\}$, form all closed sets $U_x := \mathrm{Reach}(s)\cup\mathrm{Reach}(x)$ not containing $t$ ($x\in V$). Every tight shore of this orientation is a union of the sets $U_x$ contained in it. If any $U_x$ is balanced, split there. Otherwise form all prefix unions of the sets $U_x$ of size $< N/4$ in parallel, in vertex order. If the union reaches size $N/4$, the first prefix to do so has size in $[N/4,N/2)$ and is balanced. If no orientation gives a balanced shore, discard empty and singleton unions. In each remaining orientation the full union is the largest small tight shore, since it contains every small tight shore of that orientation. Keep the inclusion-maximal ones $A_1,\dots,A_t$ over all orientations.

\begin{lemma}[Combinatorial uncrossing and simultaneous contraction]\label{lem:uncross}
In a connected piece with no balanced tight odd shore, let $A_1,\dots,A_t$ be the inclusion-maximal nontrivial small tight shores. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Every intersection of $k\ge 2$ distinct sets among $A_1,\dots,A_t$ has even cardinality.
\item The disjoint residuals $B_i := A_i \setminus \bigcup_{j<i} A_j$ ($1\le i\le t$) are all tight odd shores, and each $B_i$ contains a vertex belonging to no other $A_j$.
\item Simultaneously contracting all nonsingleton $B_i$ leaves a central quotient with no nontrivial tight odd cut, and every contracted child piece has order at most $N/4 + 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $c(S) = x(\delta S)$. For any two tight odd sets $X,Y$: if $|X\cap Y|$ is odd, then $c(X\cap Y)+c(X\cup Y) \le c(X)+c(Y) = 2$ and both $X\cap Y, X\cup Y$ are odd, so both are tight. If $|X\cap Y|$ is even, then $X\setminus Y$ and $Y\setminus X$ are odd and
\begin{equation}\label{eq:even-submod}
2 = c(X)+c(Y) = c(X\setminus Y) + c(Y\setminus X) + 2\, x\bigl(E(X\cap Y,\, V\setminus(X\cup Y))\bigr),
\end{equation}
forcing both $X\setminus Y$ and $Y\setminus X$ to be tight and $x(E(X\cap Y, V\setminus(X\cup Y)))=0$.

For (1), if $|A_1\cap A_2|$ were odd, then $A_1\cup A_2$ would be tight odd of size $< N/2$. With no balanced shore, $|A_1\cup A_2| < N/4$, contradicting maximality of $A_1, A_2$. Suppose for contradiction that $k\ge 3$ is minimum such that some $k$ sets, say $A_1,\dots,A_k$, have odd intersection. Take any distinct $i,j\in\{1,\dots,k\}$ and subtract the other $k-2$ sets successively from $A_i$. By inclusion-exclusion, every overlap removed at an intermediate step involves only intersections of between $2$ and $k-1$ sets from $\{A_1,\dots,A_k\}$, hence is even. By~\eqref{eq:even-submod}, the residual $R_{ij} := A_i \setminus \bigcup_{r\in\{1,\dots,k\}\setminus\{i,j\}} A_r$ remains tight odd. Now $|R_{ij}\cap A_j|$ equals an alternating sum over subsets of $\{1,\dots,k\}\setminus\{i,j\}$ whose only odd term is the full $k$-fold intersection, so $|R_{ij}\cap A_j|$ is odd. Thus $R_{ij}\cup A_j$ is tight odd of size $< N/2$, hence small, so maximality of $A_j$ forces $R_{ij}\subseteq A_j$.

It follows that no vertex of $U := \bigcup_{r=1}^k A_r$ lies in only one $A_r$, and for every pair $\{i,j\}\subseteq\{1,\dots,k\}$, the cell $C_{ij}$ of vertices belonging to \emph{precisely} $A_i$ and $A_j$ equals $R_{ij}$ and is therefore odd, so $c(C_{ij})\ge 1$. Moreover, no support edge can leave $U$: any $u\in U$ lies in at least two sets $A_a\cap A_b$, and~\eqref{eq:even-submod} forbids support edges from $A_a\cap A_b$ to $V\setminus(A_a\cup A_b)\supseteq V\setminus U$. Connectivity forces $U = V$. Finally, every edge between two distinct cells $C_{ij}, C_{i'j'}$ crosses at least $|\{i,j\}\triangle\{i',j'\}|\ge 2$ of the sets $A_1,\dots,A_k$, and every edge from $C_{ij}$ to $U\setminus\bigcup C_{i'j'}$ crosses at least $1$ of them. Summing over all $\binom{k}{2}$ pairs gives $\binom{k}{2} \le \sum_{\{i,j\}} c(C_{ij}) \le \sum_{r=1}^k c(A_r) = k$, forcing $k=3$. Yet three small sets satisfy $|A_1\cup A_2\cup A_3| < 3N/4 < N = |V|$, contradicting $U=V$. This proves (1).

For (2), subtracting $A_1,\dots,A_{i-1}$ successively from $A_i$ removes even overlaps at each step by (1) and inclusion-exclusion, so $B_i$ is tight odd by~\eqref{eq:even-submod}. Likewise $A_i\setminus\bigcup_{j\ne i} A_j$ has odd size, so it is nonempty and lies in $B_i$.

For (3), if the central quotient had a nontrivial tight odd cut, lifting it to the current piece and taking its small shore $S$ would satisfy $S\subseteq A_i$ for some $i$. Because $S$ is a union of contracted residuals and untouched vertices, and every other residual $B_j$ ($j\ne i$) contains a vertex outside $A_i$, $S$ can contain only $B_i$. Yet every vertex of $A_i$ belongs to some $B_j$ ($j\le i$), forcing $S = B_i$, which is a singleton in the quotient. Clearly $|B_i| \le |A_i| < N/4$, so each inside contraction has order at most $N/4 + 1$.
\end{proof}

To justify passing to contracted pieces and identifying terminal quotients with unique-perfect-matching graphs, we maintain an exact \emph{minimal-face} invariant (since, before contraction removes nontrivial tight odd cuts, the positive support $\mathrm{supp}(x)$ alone can contain extra matchings outside the face that keep $p$).

\begin{lemma}[Projected-face gluing invariant]\label{lem:face-glue}
At every recursive piece $G_c$ with projected marginal vector $x_c$ (retaining original edge labels across contractions), let $\mathcal{F}_c$ denote the minimal face of the perfect matching polytope of $G_c$ containing $x_c$, and let $e_{\mathrm{ext}}$ be the distinguished labelled edge of $M$ incident to the exterior vertex $v_{\mathrm{ext}}$ (initially $e_{\mathrm{ext}} = p$). Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Initially $\mathcal{F}_p$ is the minimal face containing $x = \frac{1}{1+|\calN_p|}(\chi_M + \sum_{N\in\calN_p}\chi_N)$, and $M$ is the sole vertex of $\mathcal{F}_p$ using $p$.
\item Whenever $G_c$ is split along a tight odd shore $S$ ($x_c(\delta S)=1$) into contractions $G_{\mathrm{in}}$ (collapsing $V\setminus S$) and $G_{\mathrm{out}}$ (collapsing $S$) with projected marginals $x_{\mathrm{in}}, x_{\mathrm{out}}$ and minimal faces $\mathcal{F}_{\mathrm{in}}, \mathcal{F}_{\mathrm{out}}$, the vertices of $\mathcal{F}_{\mathrm{in}}$ and $\mathcal{F}_{\mathrm{out}}$ are precisely the projections of the vertices of $\mathcal{F}_c$, and \emph{every} pair of vertices $(N_{\mathrm{in}}, N_{\mathrm{out}})\in \mathcal{F}_{\mathrm{in}}\times\mathcal{F}_{\mathrm{out}}$ sharing the same labelled crossing edge $e\in\delta S$ glues to a vertex of $\mathcal{F}_c$.
\item Consequently, under every balanced split and every simultaneous contraction of the disjoint tight residuals $B_1,\dots,B_t$ of Lemma~\ref{lem:uncross}, each child piece inherits the property that the projection of $M$ is the \emph{sole vertex of its minimal face} using its distinguished labelled edge $e_{\mathrm{ext}}$. Furthermore, every surviving tested edge $r$ retains the same labelled membership status under projection and every changed alternating cycle $N\triangle M$ projects consistently on surviving off-matching edges.
\item At a terminal piece (free of nontrivial tight odd cuts at $x_c$), the inequalities tight at $x_c$ are solely the degree equations and zero-coordinate constraints $y_e = 0$ ($e\notin\mathrm{supp}(x_c)$), so the vertices of $\mathcal{F}_c$ coincide \emph{precisely} with the perfect matchings of the positive support $\mathrm{supp}(x_c)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) holds because the uniform average $x$ assigns strictly positive weight to every vertex of the exposed face $\mathcal{F}_p$ and zero weight outside it, placing $x$ in the relative interior of $\mathcal{F}_p$.

For Part~(2), since $x_c$ lies in the relative interior of $\mathcal{F}_c$, it is a strictly positive convex combination of all vertices of $\mathcal{F}_c$. Projecting shows that every projected vertex of $\mathcal{F}_c$ receives positive weight in $x_{\mathrm{in}}$ and $x_{\mathrm{out}}$ and therefore lies in $\mathcal{F}_{\mathrm{in}}$ and $\mathcal{F}_{\mathrm{out}}$. Conversely, $x_{\mathrm{in}}$ and $x_{\mathrm{out}}$ lie in the relative interiors of $\mathcal{F}_{\mathrm{in}}$ and $\mathcal{F}_{\mathrm{out}}$, so they admit strictly positive convex mixtures charging every vertex of $\mathcal{F}_{\mathrm{in}}$ and $\mathcal{F}_{\mathrm{out}}$, respectively, with identical marginals on $\delta S$. Conditioning both mixtures on the unique crossing labelled edge $e\in\delta S$ (which has positive marginal in both) and coupling them independently produces a convex combination of perfect matchings of $G_c$ whose marginal vector equals $x_c$. Every matching with positive probability in this glued mixture must satisfy with equality every inequality of the perfect matching polytope that is tight at $x_c$, and therefore belongs to the minimal face $\mathcal{F}_c$. Thus every compatible pair $(N_{\mathrm{in}}, N_{\mathrm{out}})$ glues to a vertex of $\mathcal{F}_c$.

For part~(3), let $d$ be the parent's distinguished edge. Orient a split so that $S$ avoids the exterior vertex. The outside child keeps $d$. The inside child has the contracted complement as exterior vertex and the unique matched edge $f$ crossing $S$ as distinguished edge. A second inside matching using $f$ could be glued to the outside projection of $M$. This would preserve $d$ in the parent, including when $d=f$. A second outside matching using $d$ could be glued to any inside completion on its crossing label, which exists by its positive marginal. Both contradict uniqueness at $d$.

For disjoint shores, contract those avoiding the exterior vertex first. If one contains that vertex, split off its complement last. Each remaining disjoint shore keeps its size and crossing labels until processed, and its marginal cut value stays one. This sequential argument proves the invariant for the simultaneous star of contractions, which the circuit forms in one stage.

To check signs, take an original matching in $\calN_p$. A tight cut has one crossing edge from each matching. If these labels agree, the single difference cycle stays on one side and projects to itself or disappears. If they differ, the two crossing edges split the cycle into two arcs. Each projection shortens one arc through the contracted vertex, preserving the cyclic order and the direction of every surviving label, even for a two-edge cycle of parallel labels. A surviving tested label belongs to a projection exactly when it belonged to the original matching. Hence when a surviving $r$ changes, its oriented contribution on every surviving off-matching edge is unchanged. The argument iterates over all splits and allows different original matchings to project to the same matching.

Part~(4) follows directly from Edmonds' description of the perfect matching polytope (Lemma~\ref{lem:cone}): when no nontrivial odd-cut inequality is tight at $x_c$, the face $\mathcal{F}_c$ is cut out purely by the degree constraints and $y_e = 0$ for $e\notin\mathrm{supp}(x_c)$, so its vertices are exactly the perfect matchings supported on $\mathrm{supp}(x_c)$.
\end{proof}

\begin{remark}[Why both the direct flow and face constraints matter]
Let $M=\{01,23,45\}$ have cost $0$ and $p=01$. First, if the off-matching edges are $02,04$ (cost~$1$) and $13,15$ (cost~$0$), then $\calN_p$ has two matchings, one of which \emph{retains} $r=23$. Omitting its direct flow on $r$ would yield flow value $2/3$ instead of $1$, whereas setting the direct flow on $r$ to $x_r=2/3$ recovers unit flow. Second, if instead the off-matching edges are $02,03,14,15$ (cost~$0$) and $24,35$ (cost~$1$), then $\calN_p = \{\{02,14,35\},\, \{03,15,24\}\}$, whose positive support also admits $\{01,24,35\}$ (cost~$2$), which keeps $p=01$ and lies outside $\mathcal{F}_p$ because it crosses the tight shore $\{0,2,3\}$ three times. Only after splitting $\{0,2,3\}$ (Lemma~\ref{lem:face-glue}(4)) do the perfect matchings on each projected support coincide with the vertices of the corresponding face.
\end{remark}

For $N\ge8$, a balanced split gives child orders at most $3N/4+1\le7N/8$. In the other case the central piece is terminal and each inside piece has order at most $N/4+1$. The two-vertex case is already terminal. Each nontrivial split conserves the sum of orders minus two per piece, including the central piece of a star. The pieces have order at least four after a nontrivial split, so each level has $O(n)$ records. A single level uses $\NC^2$ reachability, comparisons and prefix sums. With $O(\log n)$ levels the depth is $O(\log^3 n)$.

\subsection{Balanced interval trees on unique-perfect-matching pieces}\label{sec:upm}

In each terminal piece, by Lemma~\ref{lem:face-glue}(3)--(4) the vertices of the projected minimal face coincide with the perfect matchings of the positive support, and the projection of $M$ is the sole such matching using the distinguished edge $e_{\mathrm{ext}}$. Removing the two endpoints of $e_{\mathrm{ext}}$ leaves a graph $H$ (possibly empty) whose projected matching $J_0$ is its \emph{unique} perfect matching (a second perfect matching would extend with $e_{\mathrm{ext}}$, contradicting Lemma~\ref{lem:face-glue}(3)). Moreover, $H$ contains no off-matching edge parallel to any edge of $J_0$ (which would create a $2$-cycle and a second perfect matching). In any matching of the terminal piece other than the projection of $M$, the symmetric difference is a single alternating cycle through $e_{\mathrm{ext}}$, whose restriction to $H$ is a single simple \emph{saturated path} (a simple alternating path starting and ending with edges of $J_0$, possibly empty if the change uses a parallel copy of $e_{\mathrm{ext}}$).

We deduplicate any parallel off-matching edges in $H$ when building the interval tree below---keeping parallel edges between the same endpoints visits the exact same sequences of matched pairs---while retaining all original labelled edges and their costs for the final dynamic programming table in Section~\ref{sec:dp}.

We construct in $\NC^3$ a tree of arity at most $3$ on the $l$ matched pairs of $H$ such that every subtree meets every saturated path of $H$ in a contiguous interval of its pair sequence. We use the blossom relation of~\cite[Definition~2.8]{nguyen19} and the lifting argument of its Lemma~2.12. Identify each matched pair with its two endpoints. For a set $S$ of matched pairs, an \emph{excursion} from $S$ is a nonmatching edge leaving $S$, followed by a nonempty saturated path outside $S$, followed by a nonmatching edge returning to $S$ (the two contact vertices in $S$ may coincide). Call $S$ \emph{closed} if it admits no excursion (so every saturated path meets $S$ in an interval), and write $H(S)$ for the intersection of all closed supersets of $S$. A \emph{blossom} based at an endpoint $v$ of pair $b$ consists of two distinct nonmatching edges $vu, vw$ ($u,w\notin b$) together with a saturated path joining $u$ and $w$ in $H-b$. Draw a directed arrow $b\to c$ for every pair $c$ on that path, and let $K(b)$ be the set of pairs reachable from $b$ via these arrows (including $b$).

\begin{lemma}[Two-generator blossom closure and $\NC^2$ membership]\label{lem:closure}
In any simple graph $H$ with unique perfect matching $J_0$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every set $S$ of matched pairs,
\begin{equation}\label{eq:closure}
H(S) = \bigcup_{b\in W(S)} K(b) = \bigcup_{b,c\in S} H(\{b,c\}),
\end{equation}
where $W(S) := S \cup \{b : \text{some saturated path between two distinct pairs of } S \text{ uses } b\}$ (and $b=c$ is allowed in the second union).
\item All pairwise closures $H(\{b,c\})$ are computable in deterministic logspace-uniform $\NC^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), a closed set containing both contacts of an excursion contains the entire excursion. Otherwise a maximal segment outside that set gives a forbidden excursion. This also shows that intersections of closed sets are closed. Thus $H(S)$ contains $\bigcup_{b\in W(S)} K(b)$. For $S=\varnothing$ both sides are empty.

Conversely, contract nonempty $S$ into a single exposed vertex $z$, retaining all edges to $H-S$. A blossom based at $z$ gives arrows from $z$ to its internal matched pairs. Repeatedly shrink such a blossom into $z$ until none remains. No alternating cycle is created, since none uses an exposed vertex. The final absorbed region is closed. Indeed, any remaining excursion would become a blossom at $z$ after contraction. At each shrinking the two attachment edges and a nonempty outside saturated path are precisely such a blossom. We prove by induction on the number of shrinkings that every absorbed pair is reachable by blossom arrows from $z$ in the initial exposed graph. It suffices to lift past one shrinking of a blossom $C$ based at $z$. Arrows from pairs outside $C$ survive unchanged. Let a blossom based at the shrunk vertex have contacts $u,w\in C$ and outside segment $R$ (beginning and ending with nonmatching edges). If $u=w$, $R$ is already a blossom based at $u\in C$. Otherwise $C$ splits starting at $z$ into three arcs $P, Q, T$ with endpoints $z, u, w, z$ in order (allowing length $0$ at $z$). If $P,T$ both have even length, $P \cup R \cup T$ is a blossom at $z$. If exactly one of $P,T$ is even, $Q\cup R$ is a blossom based at the contact on the even side (already reached in $C$). If both $P,T$ are odd, $Q\cup R$ is an alternating cycle, impossible. Finally, the first arrow leaving $z$ in the initial exposed graph lifts either to a saturated path between two distinct pairs of $S$ or to a blossom at a vertex of $S$ (joining opposite endpoints of the same pair of $S$ would close an alternating cycle). This proves the first equality in~\eqref{eq:closure}, and the second follows immediately because every pair in $W(S)$ belongs to $W(\{b,c\})$ for some $b,c\in S$.

For (2), we count saturated paths between any two distinct nonmate vertices $i,j$ in $H$ via our $\NC^2$ series. First note that if $ij$ is already an edge of $H$, then $H$ has \emph{zero} saturated paths from $i$ to $j$ (any saturated path from $i$ to $j$ together with the existing edge $ij$ would form an alternating cycle, contradicting uniqueness of $J_0$). For nonadjacent nonmates, adjoin the fresh edge $e^*=ij$ of variable $y$ and cost one, keeping all old edges at cost zero. Because $J_0$ is unique in $H$, it remains the unique minimum-cost matching with gap $g\ge 1$. By the already proved Theorem~\ref{thm:firstgap}(1) and~\eqref{eq:hLh}, the exact number of perfect matchings using the marked copy $e^*$---which are in bijection via symmetric difference with saturated paths from $i$ to $j$ in $H$---equals
\[
\left.\frac{\partial}{\partial y}\sum_{h=1}^l L_h\right|_{y=0,\, x_{\mathrm{old}}=1}
= \sum_{h=0}^{l-1} (F_h)_{ij}\big|_{x_{\mathrm{old}}=1}.
\]
(For mates $j=i^*$, the unique saturated path is their own edge $ii^*$.) Computing $F\bmod s^l$ at all $x_e = s$ ($w\equiv 0$) by Proposition~\ref{prop:schulz} gives all saturated-path counts in $\NC^2$. To test membership in $W(\{x,y\})$ for distinct pairs $x,y$: $x$ and $y$ themselves are directly included, and any third pair $c\notin\{x,y\}$ lies on a saturated path between $x$ and $y$ iff deleting both endpoints of $c$ strictly decreases the saturated-path count between some endpoint of $x$ and some endpoint of $y$. Similarly, to compute all blossom arrows $b\to c$: for each base vertex $v\in b$, delete both endpoints of $b$ and examine every unordered pair of distinct neighbors $u,w$ of $v$ in $H-b$. If $w=u^*$ (mates), directly include the arrow $b\to \{u,u^*\}$. Otherwise $u\in x$ and $w\in y$ belong to distinct pairs $x\ne y$: if the saturated-path count between $u$ and $w$ in $H-b$ is positive, directly include the endpoint pairs $b\to x$ and $b\to y$, and test every third pair $c\notin\{b,x,y\}$ by deleting both endpoints of $c$ from $H-b$ and checking whether the saturated-path count between $u$ and $w$ strictly decreases. Computing transitive closure of the arrow graph in $\NC^2$ (Boolean squaring) yields all $K(b)$ and hence all $H(\{b,c\})$ in $\NC^2$.
\end{proof}

We also use Kotzig's matched-bridge lemma~\cite{kotzig59} in the generality of loopless labelled multigraphs: every nonempty loopless labelled multigraph $H$ with a unique perfect matching $J_0$ has a \emph{matched bridge} (an edge $e_b\in J_0$ whose removal disconnects its two endpoints). Indeed, a degree-$1$ vertex yields a matched bridge. Otherwise take a longest saturated path $P$. Every off-matching edge from the final vertex of $P$ must return to $P$ (else it extends $P$ by a matched pair). Returning to an even-indexed vertex (indexing from $0$) closes an alternating cycle, impossible. Returning to an odd-indexed vertex closes an odd cycle $C_{\mathrm{odd}}$ internally matched except at its first vertex. Contracting $C_{\mathrm{odd}}$ to a single vertex, discarding any resulting self-loops, and keeping parallel edge labels yields a smaller loopless labelled multigraph whose projected matching remains its \emph{unique} perfect matching: any perfect matching of the contraction uses one edge incident to the contracted vertex, which lifts along the remaining even path of $C_{\mathrm{odd}}$ to a perfect matching of $H$ (existence of a lift suffices, without assuming anything about chords of $C_{\mathrm{odd}}$). Induction supplies a matched bridge in the contraction, which remains a matched bridge before contraction. Matched bridges are found in $\NC^2$ by parallel reachability after edge deletion.

\begin{lemma}[Balanced UPM interval-tree recursion]\label{lem:upm-tree}
Given a simple graph $H$ with unique perfect matching $J_0$ on $l\ge 0$ pairs, deterministic logspace-uniform $\NC^3$ circuits construct a rooted tree of arity at most $3$ with leaves $J_0$ (the empty tree when $l=0$) such that every node meets every saturated path of $H$ in an interval of its pair sequence.
\end{lemma}

\begin{proof}
If $l=0$, return the empty tree. If $1\le l < 16$, split sequentially at a matched bridge $e_b$ (dividing $J_0\setminus\{e_b\}$ into two sides with no edges between them, placing unattached components arbitrarily, giving arity at most $3$ with $e_b$ as a child) in $O(1)$ rounds.

Now suppose $l\ge 16$, and set $h := \ceil{l/8}\ge 2$. We have $4h - 3 \le l$ (so $3(h-1)\le l-h$) and $3h \le l$. Compute all $1$- and $2$-generator closures $H(\{b,c\})$ in $\NC^2$ (Lemma~\ref{lem:closure}(2)). Among the full set $J_0$ and all $1$- and $2$-generator closures of size at least $h$, pick one of minimum size, say $A$.
\begin{itemize}
\item If $|A| \le l - h$, put $B := A$.
\item Otherwise $|A| > l - h$. Find a matched bridge $e_b$ inside $A$ (in $\NC^2$). Removing $e_b$ partitions $A\setminus\{e_b\}$ into two groups with no edges between them and each endpoint of $e_b$ adjacent only to its own group. Let $U$ be the larger group, so $|U| \ge (|A|-1)/2 \ge (l-h)/2 \ge h$. Notice $U$ is closed: no excursion from $U$ can exit $A$ (as $A$ is closed), and within $A$ an excursion would have to cross $e_b$ twice to return, impossible on a saturated path. Because $U\subsetneq A$, minimality of $A$ implies $|H(\{u,v\})| \le h-1$ for all $u,v\in U$. Fix any ordering on $U$ and test all prefixes in parallel using~\eqref{eq:closure} ($H(S)=\bigcup_{u,v\in S} H(\{u,v\})$): since $H(U)=U$ has size $\ge h$ while singletons have size $< h$, there is a first prefix $Y\cup\{x\}$ with $|H(Y\cup\{x\})|\ge h$, where $|H(Y)|\le h-1$. Next test $H(\{x\}\cup Y_k)$ in parallel for all prefixes $Y_0=\varnothing, Y_1,\dots,Y_{|Y|}=Y$ of $Y$. At the first index $k\ge 1$ (adding $y\in Y$) where $|H(\{x\}\cup Y_k)|\ge h$, equation~\eqref{eq:closure} gives
\[
H(\{x\}\cup Y_k) \subseteq H(\{x\}\cup Y_{k-1}) \cup H(Y) \cup H(\{x,y\}),
\]
so $B := H(\{x\}\cup Y_k)$ is closed and satisfies $h \le |B| \le 3(h-1) \le l-h$.
\end{itemize}
Recurse independently in parallel on $H[B]$ (size $|B|\le l-h \le \frac{7}{8}l$) and on the contracted graph $H/B$ obtained by replacing $B$ with a single matched pair $z_B$ and connecting both its endpoints to every exterior vertex having any neighbor in $B$ (size $l - |B| + 1 \le l - h + 1 \le \frac{15}{16}l$ for $l\ge 16$). Any alternating cycle in $H/B$ would have to use $z_B$, whose exterior segment would be an excursion from $B$, impossible. Thus $H/B$ still has a unique perfect matching. Every saturated path of $H$ meeting $B$ enters and leaves $B$ at most once (as $B$ is closed), so replacing its interval in $B$ by $z_B$ projects it to a saturated path of $H/B$. Substituting the tree for $B$ at the leaf $z_B$ preserves the interval property for all saturated paths. Since both recursive subproblems shrink by a factor of at most $15/16$, there are $O(\log n)$ recursion levels, each taking depth $O(\log^2 n)$, giving logspace-uniform $\NC^3$.
\end{proof}

\paragraph{Assembling the tree on the original pairs.}
We give the details because a cut in a quotient can have a different boundary after substitution. Write $V_{\rm act}$ for the vertices of the active support and fix the original exterior endpoint $v_0$ of $p$. Lift each split back to this support and orient its shore away from $v_0$. The resulting shores are laminar. Indeed, a subsequent split treats the opposite side of every previous split as one vertex, so the new shore is contained in a previous shore, contains it, or is disjoint from it. A simultaneous split has the same property by its star description. Include as root $R$ the active support minus $v_0$.

For each such shore $R$, the corresponding terminal quotient has exterior vertex $V_{\rm act}\setminus R$. Its other vertices are the maximal proper child shores in $R$ and the remaining singletons. This description follows by replacing each split by its two contractions and rooting the resulting tree of pieces at $v_0$. Write $u_R$ for the original endpoint in $R$ of the unique matching edge leaving it. For a singleton $U$, put $u_U$ equal to its vertex. We construct a tree on the matched pairs internal to $R$, whose union of endpoints is $R\setminus\{u_R\}$. Call this the private tree of $R$, empty for a singleton.

Delete the exterior vertex and its mate $U_0$ in the terminal quotient. Apply Lemma~\ref{lem:upm-tree} to what remains. A quotient matching edge joining $U$ to $U'$ represents the original pair $u_Uu_{U'}$. Replace its leaf by a node with the following children together: that original pair and the two private trees of $U,U'$. Omit empty trees and suppress unary nodes. The resulting subtree covers $U\cup U'$. Finally, join the expanded interval tree to the private tree of $U_0$. Since $u_{U_0}=u_R$, the claimed leaf set follows by induction. At the root join this private tree, the leaf $p$, and a balanced tree on isolated pairs.

For every $N\in\calN_p$, each subtree of the assembled tree $T_p$ has at most two crossing edges in $N\setminus M$. For a union of whole quotient pairs, all crossing labels survive projection, and the changed pairs in the quotient lie on one saturated path, possibly empty. The interval property gives at most two exits, including the possible connections to the deleted vertices. A private tree covers a tight shore minus a single vertex, with at most one exit across the shore and one more at the removed vertex. An original pair has at most two exits and isolated pairs have none. This accounts for every node. Grouping two children of a three-child substitution separately would require an additional argument.

\paragraph{Uniform construction.}
The two splitting procedures run successively, with all terminal interval trees constructed concurrently. For interval splits the sum of the two child sizes minus one per child is $l-1$, so the number of active records stays polynomial, including the constant-size final steps. Allocate padded records, with incidence masks for original labels and vertices. Compute child records by parallel comparisons, prefix ranks and indexed selection, breaking all choices by the first admissible index. In particular a shore is lifted by taking the union of the original vertex sets of its members. Inclusion comparisons give all parent pointers. Assemble the tree by linking the indicated roots to leaf positions, bypassing empty and unary positions by pointer doubling. An empty private tree is recognized from its shore size. The interval substitutions likewise need only their stored root and leaf pointers. Each lookup is a parallel masked selection. This wiring phase takes $O(\log^2 n)$ depth and does not traverse the possibly deep assembled tree sequentially. All allocated indices have logarithmic length, and the fixed loop bounds, comparisons and Boolean reduction trees are generated in logspace. The overall construction is in $\NC^3$.

\subsection{Parallel tree contraction, witness search, and exact endpoint counting}\label{sec:dp}

\paragraph{Parallel tree contraction (rake-compress).}
We spell out how to evaluate the two tree computations since the substitution tree may be deep. Treat each node as a table on its parent state and its at most three child states. The state ranges have polynomial size. Use a dummy root state to specify the output. A local relation describes which tuples are valid, with their local weights in the counting computation. These tables refer to the \emph{original} subtrees. Compute all subtree leaf masks by reachability before contraction. Thus a table with four incident indices does not require a bound of two or four crossings for an arbitrary union of subtrees.

Use parallel tree contraction~\cite{mr89}. Merge adjacent tables by multiplying and summing over their shared index, using AND and OR for Boolean tables. A leaf merged into its parent or two consecutive unary nodes merged together never increase the maximum number of incident indices. A constant number of modular products and a polynomial sum per entry cost $O(\log n)$ depth, with all entries formed concurrently.

If at least a tenth of the nodes are leaves, absorb all leaves into their parents in at most three substeps. Otherwise, with $L$ leaves and $N$ nodes, there are at most $L-1$ branching nodes, more than $4N/5$ unary nodes and at most $2L$ maximal chains of unary nodes. Pair consecutive unary nodes from the top of each chain. At most one unary node per chain is left over, so this also removes a constant fraction of the nodes. Pointer doubling finds chain positions in $O(\log^2 n)$ depth including indexed reads. After $O(\log n)$ rounds the value remains at a single node. The same padded-record implementation as above gives uniform $\NC^3$. In the Boolean computation store a compatible eliminated index for each true output tuple. Each reverse round then needs only constantly many indexed reads in parallel, recovering a consistent assignment of all original states.

\paragraph{Finding a matching of cost $a_0+g$.}
Run the following in parallel for every $p\in M$ with $\calN_p\ne\varnothing$ (picking the first such $p$). On $T_p$, retain all original labelled off-matching edges and their costs $c_e = 2w(ij) - w(ii^*) - w(jj^*)$ from~\eqref{eq:spec}. Because $c_e$ already includes the factor of~$2$, any matching $N = M\triangle C$ satisfies $\sum_{e\in N\setminus M} c_e = 2(w(N)-w(M))$. Each tree-edge state records a set of at most $2$ crossing off-matching edges together with the accumulated \emph{signed} doubled excess $\sum c_e \in [-4mW, 4mW]$ of internalized off-matching edges. The state count is polynomial. Partial sums may be negative even when $g>0$. A leaf $q$ allows either keeping $q$ (only if $q\ne p$) or replacing $q$ by two incident off-matching edges (one at each endpoint). At a node combine all child states together. An edge between two children must occur on both of their boundaries or on neither. Match the two occurrences and charge $c_e$ once. Retain just the edges leaving the node, rejecting more than two. These rules enforce degree one at every vertex and charge each selected off-matching edge at its lowest common ancestor. Hence a true root entry represents an actual perfect matching omitting $p$. By the two-exit property of $T_p$, the root Boolean entry at empty boundary and accumulated doubled excess $2g$ is $\mathrm{true}$. During each rake-compress merge, record for each true output state the lexicographically least compatible eliminated state tuple. Undoing the $O(\log n)$ contraction rounds in reverse order ($O(\log^2 n)$ depth, reading disjoint choices concurrently) recovers the exact off-matching edges of a witness matching $N\in\calN_p$ of cost $a_0+g$ in $\NC^3$. By Section~\ref{sec:reweight}, this also proves Theorem~\ref{thm:minmean}(3).

\paragraph{Counting at $a_0+2g$.}
Define $Z := \exp(L) = (\det K / \det J)^{-1/2} \in \Q[[x]]$. We first verify that $Z$ actually has integer coefficients and characterize $[x^u]Z$ at loads at most $2$.

\begin{lemma}[Integrality and the forest formula]\label{lem:forest}
Let $Z=\exp L$ in the original edge variables.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $Z = \exp(L)$ lies in $\Z[[x]]$.
\item Let $x^u$ be any balanced monomial with every vertex load $\rho_i \le 2$. Distinguish $u_e$ labelled copies of each off-matching edge $e$. At each matched pair $ii^*\in M$, choose a local wiring of the incident copy ends:
\begin{itemize}
\item For $\rho_i=0$, do nothing. For $\rho_i=1$, connect the unique end at $i$ to the unique end at $i^*$.
\item For $\rho_i=2$, either pair the two ends at $i$ bijectively with the two ends at $i^*$ (two choices), or connect the two ends at $i$ to each other, the two ends at $i^*$ to each other, and place a \emph{link} between these two connections.
\end{itemize}
The edge copies and ordinary connections form unoriented loops. Form the multigraph whose vertices are these loops and whose edges are the links. Retain only configurations whose loop-link multigraph is a forest (no self-loop link, parallel links, or link cycle), weighted by $(-2)^j$ where $j$ is the number of links. Then
\begin{equation}\label{eq:forest}
[x^u] Z = \frac{1}{\prod_e u_e!} \sum_{\text{retained forest configurations}} (-2)^j.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), reduce~\eqref{eq:KFD} modulo $2$: over $\mathbb{F}_2[[x]]$, $K_0 = J - A$ is symmetric with zero diagonal (alternating), and its inverse is alternating since $v^\top K_0^{-1} v = u^\top K_0 u = 0$ for $u = K_0^{-1} v$. Uniqueness degree by degree gives $D \equiv 0 \pmod{2}$. Let $P_0 \in 1 + (x)\Z[[x]]$ sum the products of off-diagonal entries of $K$ over all perfect matchings (with constant term $1$). Expand $\det K / \det J \pmod 4$ and group permutations by their unoriented cycle decompositions before cancelling: each fixed point picks up a factor of $2$ (from $D\equiv 0\pmod 2$), and each cycle of length $\ge 3$ pairs with its opposite orientation to contribute a factor of $2$. Since $n$ is even, any permutation containing an odd cycle (including a fixed point) must contain at least two odd cycles and therefore vanishes modulo $4$. Every surviving permutation consists solely of transpositions and $r\ge 0$ even cycles of length $\ge 4$, matching $P_0^2$ modulo $4$ because a union of $r$ long even cycles has multiplicity $2^r$ in both $\det K/\det J$ and $P_0^2$ (signs agree for $r=0$, agree modulo $4$ for $r=1$ since $2\equiv -2\pmod 4$, and both vanish modulo $4$ for $r\ge 2$). Hence $\det K / \det J = P_0^2 (1 + 4T)$ for some $T\in (x)\Z[[x]]$, so $Z = P_0^{-1} \sum_{k\ge 0} (-1)^k \binom{2k}{k} T^k \in \Z[[x]]$.

For (2), the empty monomial $x^0 = 1$ contributes $+1$ to $Z$ directly. For nonempty $x^u$, we first prove the connected version for $[x^u] L$ by polarizing: distinguish $u_e$ labelled copies of each edge $e$, mark one labelled copy of an edge $ij$ in direction $j\to i$, and differentiate with respect to all remaining labelled copies before evaluating at $x=0$. Differentiating $L$ with respect to the marked copy via~\eqref{eq:hLh} produces $F_{ij}$ (read the walk from $i$ to $j$), and polarizing the remaining copies multiplies $[x^u]L$ by $\prod_e u_e!$. Write $d_v := D_{vv}$. From $F = J + J(A-D)F$ and $F_{vv}=0$, we obtain
\begin{equation}\label{eq:walk-dv}
F = \bigl(I - J(A-D)\bigr)^{-1} J, \qquad
d_v = \frac{\sum_w A_{vw} F_{w v^*}}{F_{v v^*}},
\end{equation}
and entry $(v,v)$ of $KF=I$ gives $F_{v^* v} = 1 + \sum_w A_{vw} F_{wv}$. Under the pair scaling $R$ of Lemma~\ref{lem:support}, $d_v$ scales by $r_v^2$ and $F_{ab}$ by $r_a^{-1} r_b^{-1}$: thus every monomial of $d_v$ (and of its numerator $\sum_w A_{vw} F_{w v^*}$) has two more incidences at $v$ than at $v^*$, while every nonconstant term of $F_{v v^*}$ contains an explicit factor $A_{vw}$ incident to $v$ and therefore, by balance, has at least one incidence on \emph{each} side of $vv^*$. In a load-$\le 2$ term, the numerator of $d_v$ already consumes both available incidences at $v$, so no nonconstant term of $1/F_{v v^*}$ can enter, leaving $d_v = \sum_w A_{vw} F_{w v^*}$ inside load-$\le 2$ monomials.

Now expand the marked walk of $F_{ij}$ cyclically via~\eqref{eq:walk-dv}. Consider any maximal nonempty run of diagonal insertions $-J D$ at a single matched pair $vv^*$, bracketed by genuine off-matching edges (counting the marked copy). Because each diagonal matrix is left-multiplied by $J$, two consecutive insertions at $vv^*$ must occur at opposite mates $v$ and $v^*$, consuming two incidences at $v$ and two at $v^*$ \emph{before} counting the two bracketing off-matching edges---impossible under load $\le 2$ (longer runs are even worse). Within $d_v$, the initial off-matching edge already uses one incidence at $v$. An insertion at $v$ would add at least two. An insertion at $v^*$ would require at least two incidences there, hence at least four at $v$ by the imbalance of $d_v$. Thus the excursion returns by a genuine edge, and the same argument applies recursively. Thus each insertion $-d_v$ is isolated at its pair.

To see the two loops explicitly, follow the parent walk to $v^*$. The factor $J$ takes it to $v$ for the insertion, and the next $J$ brings it back to $v^*$. Join the two parent ends at $v^*$ directly. The expansion $A_{vw}F_{wv^*}$ starts the child at $v$ and ends with a matched step from $v$ to $v^*$. Omit that last step and join the outgoing and returning ends at $v$. The link records which two joins came from the same insertion.

Closing the parent walk with the marked copy gives the root loop. Conversely, in a connected tree of loops the mark determines the root, its traversal and the parent of every other loop. Cutting the link to a parent singles out the two labelled ends of the child join. Either end can be first, even when they belong to copies of the same edge. The remaining ordinary connections then determine that traversal. Reinstating the matched steps reconstructs the expansion uniquely. The two orders and the minus sign give a factor $-2$ per link. Finally, exponentiating $Z = \exp(L)$ partitions the labelled edge copies into unordered collections of connected trees of loops, dividing by $\prod_e u_e!$ and proving~\eqref{eq:forest}.
\end{proof}

Now consider $Z$ under the specialization~\eqref{eq:spec} truncated at $s$-degree $m$. Because the matching cone is closed under addition, every monomial $x^u$ of $Z$ still obeys~\eqref{eq:gap-bound}. At $z$-exponent $4g$ (excess $2g$), every monomial therefore has $\max_i \rho_i \le 2$. Terms with all loads $\le 1$ are disjoint unions of one or two simple alternating cycles of total excess $2g$ (each single cycle has coefficient $+1$ in $L$, and two disjoint cycles have coefficient $+1$ in $\exp L$, since $\log\det$ adds on disjoint blocks), so they count every perfect matching of cost $a_0+2g$ with exact weight $+1$ and degree $\le m$.

Every remaining nonzero monomial at excess $2g$ has at least one pair of load $2$. Taking $p\in M$ to be its \emph{first} pair (in our fixed order on $M$) of load $2$, equation~\eqref{eq:gap-bound} gives $2g \ge g\sum_{N\ne M}\lambda_N \ge g\,\rho_p = 2g$, forcing $\sum_{N\ne M} \lambda_N = 2$ with all mass supported strictly on $\calN_p$ in~\eqref{eq:Np}. Hence the nonmatching edges of every spurious monomial attributed to $p$ lie inside the union of off-matching edges of $\calN_p$, and cross every cut of the two-exit tree $T_p$ at most \emph{four} times (counted with multiplicity, since the monomial is twice a convex combination of $\calN_p$).

If $\calN_p$ is empty the correction is zero. For every other $p$, work on $T_p$ with the off-matching labels of positive marginal in $\mathcal F_p$. The correction at $p$ is computed as follows.
\begin{itemize}
\item Each tree-edge state stores the multiset of at most $4$ crossing edge occurrences (canonically tagged with copy labels $1,2$ at both endpoints if multiplicity $2$), two partitions of the exposed ends (connectivity by ordinary connections/edges alone, and connectivity including links), the internalized degree $h\le m$, and the accumulated signed doubled excess (bounded in magnitude by $4mW$). This gives $\poly(n)$ states per tree edge. (The DP may also visit balanced load-$\le 2$ multisets outside the matching cone that satisfy the boundary-$4$ bound. This is harmless because the boundary bound depends only on the edge multiset, never splitting the cancelling forest sum of a fixed monomial, which vanishes by Lemma~\ref{lem:forest}(2).)
\item At a leaf $q\in M$, enumerate all local wirings of Lemma~\ref{lem:forest}(2) requiring load $2$ at $q=p$, load $\le 1$ for $q < p$, and load $\le 2$ for $q > p$, weighting a link by $-2$.
\item Join equal copy labels on the two sides of each internalized edge. Reject a missing counterpart. Process the constantly many joins in label order. In the ordinary partition a join either closes a path within one component or identifies two components. The first operation leaves the link graph unchanged. The second creates a link cycle exactly when the two components were already connected in the partition including links, since identifying two vertices in one tree closes their unique path. Reject in that case. Otherwise unite the components in both partitions. An ordinary loop with no exposed end can still connect two other components through links. Take transitive closure in the combined partition before restricting both partitions to the ends still exposed after all joins. A whole combined component with no exposed end can now be forgotten. These rules maintain precisely the forest test by induction.
\item \emph{Exact integer scaling.} For an off-matching edge $e$ of multiplicity $u_e\in\{1,2\}$ we have $2^{u_e}/u_e! = 2$ for \emph{both} $u_e=1$ and $u_e=2$. Multiplying the merged weight by $2$ \emph{once per distinct internalized edge} (while accruing degree $h$ and cost $c_e$ once per occurrence) scales every configuration of total degree $h$ by exactly $2^h / \prod_e u_e! \in \Z$, keeping every intermediate table entry an exact integer modulo $2^b$ without modular inverses. At the root, multiply each degree-$h$ entry at empty boundary and doubled excess $4g$ by $2^{m-h}$ and sum over $h=1,\dots,m$, giving the exact integer $2^m S_p$, where $S_p$ is the total spurious weight attributed to $p$ through degree $m$.
\end{itemize}
In parallel, if $4g > 4mW$ then no matching of cost $a_0+2g$ exists (output $0$ immediately). Otherwise compute the scaled unfiltered series $M_Z := (m!)^{m+1} Z \bmod s^{m+1} \bmod 2^b$ in $\NC^2$ over $R_{m+1}$ via
\[
M_Z = \sum_{k=0}^m \left((m!)^{m-k}\prod_{i=k+1}^m i\right) (m! L)^k \pmod{s^{m+1}} \pmod{2^b}.
\]
Here each exact integer prefactor $(m!)^{m-k}\prod_{i=k+1}^m i = (m!)^{m+1-k}/k!$ is computed as an integer product (via balanced binary product trees) before reducing modulo $2^b$, and every power $(m! L)^k$ ($0\le k\le m$) over $R_{m+1}$ is formed by computing the binary powers $(m! L)^{2^r}$ ($0\le r\le \floor{\log_2 m}$) via $\floor{\log_2 m}$ repeated squarings followed by a balanced binary product tree multiplying the selected binary powers for each $k$ (total depth $O(\log^2 n)$). Let $U_Z := \sum_{h=1}^m [s^h z^{4g}] M_Z \pmod{2^b}$. Then the exact nonnegative integer number of perfect matchings of cost $a_0 + 2g$ satisfies
\begin{equation}\label{eq:endpoint-count}
2^m (m!)^{m+1} \cdot \#\{N : w(N) = a_0 + 2g\} \equiv 2^m U_Z - (m!)^{m+1} \sum_{p\in M} (2^m S_p) \pmod{2^b}.
\end{equation}
Because intermediate cancellations are exact modulo $2^b$, only the final exact integer on the left-hand side of~\eqref{eq:endpoint-count} needs to fit below $2^{b-1}$: for any finite gap ($n\ge 4$), it is bounded by $2^m (m!)^{m+1} n!$, whose binary logarithm is at most $m + (m+1)m\log_2 m + n\log_2 n < 100(n+2)^3 - 1 = b - 1$. Lifting the nonnegative residue modulo $2^b$ and dividing by $2^m (m!)^{m+1}$ via Proposition~\ref{prop:det-div}(2) yields the exact count at $a_0+2g$ in logspace-uniform $\NC^3$. This completes the proof of Theorem~\ref{thm:firstgap} and Theorem~\ref{thm:minmean}(3).

\section{From a single optimum to a certified list}\label{sec:lists}

This section proves Theorem~\ref{thm:list}. We first show how to verify a proposed list and count beyond it. We then generate candidates by hashing.

\subsection{Partitioning by the first differing edge}

Suppose we have distinct perfect matchings $M_1,\ldots,M_s$, with $s\ge1$ polynomially bounded and $a_i=w(M_i)\le T$. Fix an order on the potential edges. For $i\ne j$ let $f(i,j)$ be the first position where the two masks differ. Define
\[
 P_i=\{f(i,j):j\ne i\},\qquad
 \mathcal R_i=\{N:\ N\text{ is a perfect matching and }
                       N|_{P_i}=M_i|_{P_i}\}.
\]
Here restriction refers to edge masks. To realize $\mathcal R_i$ on the original vertex set, delete each edge required absent and, for each edge required present, delete every other edge incident to either endpoint. Call the resulting graph $G_i$. These operations preserve $M_i$.

\begin{lemma}\label{lem:partition}
The families $\mathcal R_i$ partition all perfect matchings of $G$, each with exactly one listed matching. The graphs $G_i$ can be formed simultaneously in $\NC^1$.
\end{lemma}

\begin{proof}
The constraints for $i$ and $j$ disagree at $f(i,j)$. For coverage, start with the entire list and scan the bits of an arbitrary matching $N$. At a position where the remaining list uses both bits, keep those agreeing with $N$. At a unanimous position do nothing, \emph{even if $N$ disagrees}. The survivors always agree on every processed position and at least one survives. Thus exactly one, say $M_i$, remains at the end. Each $M_j$ with $j\ne i$ was discarded at $f(i,j)$, where $N$ agreed with $M_i$. Hence $N\in\mathcal R_i$. The scan proves coverage only. In the circuit, each possible first difference is tested by a bit inequality and parallel prefix equalities. OR over $j$ gives the required positions for $i$, followed by local edge deletions.
\end{proof}

\paragraph{Certification.}
In each $G_i$ test unique optimality of $M_i$ using Theorem~\ref{thm:minmean}(2). If any test fails, reject the list. Otherwise use Theorem~\ref{thm:firstgap}(1) to compute the local gap $g_i$ and put $q_i=a_i+g_i$, allowing infinity. The list is complete through $T$ exactly when every $q_i>T$. Indeed, any distinct matching in $G_i$ with cost at most $T$ is missing, and every missing matching belongs to one $G_i$. The first test rejects only in the presence of such an omission. This uses a constant number of successive $\NC^2$ computations.

\paragraph{Counting after certification.}
If $q=\min_i q_i$ is infinite, the list is exhaustive. Otherwise it is the least cost outside the list. Write $a=\max_i a_i$. For every finite $q_i$,
\begin{equation}\label{eq:window}
  a_i\le a<q\le q_i,\qquad
  a_i+2g_i=2q_i-a_i\ge 2q-a.
\end{equation}
Consequently the open-end tables from Theorem~\ref{thm:firstgap}(1) cover $[a,2q-a)$ in every region. At $2q-a$ use the local endpoint algorithm only in regions attaining equality in~\eqref{eq:window}. A singleton region contributes only at $a_i$. Sum the regional counts, which are disjoint by Lemma~\ref{lem:partition}. Choosing a region with $q_i=q$ and using Theorem~\ref{thm:firstgap}(2) gives the requested witness.

\begin{example}
Take the weighted $K_4$ of the introduction and a disjoint four-cycle whose two matchings cost zero and two. The two optima agree on the four-cycle. Separating them by edge $01$ alone gives two regions. The one requiring $01$ has one matching at each of costs zero and two. The other has counts $1,2,1$ at costs $0,2,4$. The sum is $2,3,1$. Fixing the common bits of the proposed list would lose every solution that changes the four-cycle, including the sole matching at the endpoint.
\end{example}

\subsection{Obtaining the list without a size promise}

Here is a self-contained version of small-family hashing~\cite{aht07,shevtsov26}. Handle odd order and the empty graph directly. Number the $D=\binom n2$ potential edges from $0$. Choose a prime
\[
 p>D\tbinom B2+1
\]
of polynomial magnitude. When $B=1$ take $p=2$. Otherwise Bertrand's postulate permits trial division up to twice the bound. For each $\alpha\in\mathbb F_p$ give edge $e_j$ the integer hash $h_j$ representing $\alpha^j$ in $[0,p-1]$, with $\alpha^0=1$. Two different masks collide modulo $p$ only at roots of a nonzero polynomial of degree at most $D-1$. If the target family has size at most $B$, some $\alpha$ separates all its members, also by integer hash sums.

For each trial put $R=m(p-1)+1$ and give $e_j$ exponent
\[
   u_j=R(w(e_j)+W)+h_j.
\]
The sum of these exponents on a perfect matching encodes its cost and hash without carries. Compute the skew determinant and all single-edge deletions with these same exponents, in parallel. Modulo two the coefficient at degree $2k$ is the parity of the number of matchings of encoded sum $k$. This follows by squaring the Pfaffian in characteristic two, or by pairing the orientations of every long permutation cycle. For each odd coefficient, form a candidate mask by marking exactly those edges whose deletion makes that coefficient even. If the band contains just one matching, this is its mask. A band can contain more than one matching. Its candidate will be checked in the same way as every other candidate.

Retain only genuine perfect matchings of cost at most $T$ and remove duplicates. If the true family has size between one and $B$, a separating trial has returned every member, since the primary field separates all costs above $T$. On any input return $\bot$ for an empty or oversized candidate list, or a failed certification. Otherwise return the certified list. Trials cannot produce a false acceptance even if all their bands suffer cancellations.

All hash parameters are bounded by a fixed polynomial in $n$. The generator can use the maximum allowed $B$ to fix $p$ for the whole family and tabulate the powers by repeated modular multiplication in logarithmic space. Proposition~\ref{prop:det-div}(1) applies with a larger fixed polynomial bound. Deduplication and sorting use pairwise comparisons, first-occurrence masks and parallel rank sums. The output is padded to the capacity bound. To list all optima without their cost, run all integer thresholds in $[-mW,mW]$ in parallel and take the least successful one. If the optimum layer is too large or absent, none succeeds. Otherwise the least successful threshold is precisely the optimum. This proves parts (1) and (2).

\subsection{A prescribed second statistic}\label{sec:stat}

Within each successful region compute the gap and the trees using only $w$. To refine a count by $r$, where $|r(e)|\le R_0$ for a fixed polynomial $R_0$, use an extra Laurent variable $y$ in~\eqref{eq:spec}. Relative to the local optimum $M_i$, substitute
\[
 x_{uv}=s z^{c_{uv}} y^{c'_{uv}},
 \qquad c'_{uv}=2r(uv)-r(uu^*)-r(vv^*).
\]
At degree $h$ the additional exponent has absolute value at most $4hR_0$. For a matching $N$ the exponent is $2(r(N)-r(M_i))$. The support and load arguments apply to each monomial before specialization. In particular the bound of four crossings at a local endpoint still holds for every contributing monomial, irrespective of its $y$-exponent.

Carry the additional signed sum in the search and correction tables, charging $c'_e$ at the same time as $c_e$. The forest test keeps or discards an entire monomial's wirings at each fixed exponent. Thus~\eqref{eq:endpoint-count} applies coefficient by coefficient, with unchanged integer scaling. The extra coordinate multiplies the number of slots and states by only a polynomial factor. The absolute coefficient bounds used for lifting follow from the same multivariate norms, and the final counts remain bounded by $n!$. Translate back to absolute values of $r$ before summing over regions, including the base entries. For a requested value at $q$, choose a region with $q_i=q$ and a positive count at that value. Trace back with the prescribed doubled difference at the root. If no such region exists the value is unattainable. This proves Theorem~\ref{thm:list}(3).

\section{Scope of verification}\label{sec:verify}

The algorithms and depth bounds above are proved analytically. The accompanying Python program compares coefficient calculations and outputs with finite enumeration. It checks the cancellation example, all unweighted simple labelled graphs of even order through six, and signed instances including a subdivided Petersen graph on which both $L$ and $\exp L$ have negative coefficients. It compares the forest formula with a multivariate exponential and tests the partition of Section~\ref{sec:lists} on incomplete as well as complete lists. The tree simulations use enumerated gap families and recursive evaluation. They do not generate uniform circuits.

A separate Lean~4 development for the single-optimum results proves the formal-series support and cycle coefficients, the mathematical candidate test, the first-gap identities and the endpoint correction identity. It also proves local contraction and interval-tree results and some nonuniform circuit lemmas. The proof-net translation is assumed in the corresponding implication. The uniform algorithms, the assembled tree computation and witness recovery, and Theorem~\ref{thm:list} are outside this formalization.

\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, shaped the framework and proof strategy, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{4pt}

\bibitem{aht07}
M. Agrawal, T. M. Hoang, and T. Thierauf.
The polynomially bounded perfect matching problem is in $\mathrm{NC}^2$.
In \emph{STACS}, Lecture Notes in Computer Science 4393, 489--499, 2007.
\doi{10.1007/978-3-540-70918-3_42}.

\bibitem{av18}
N. Anari and V. V. Vazirani.
Planar graph perfect matching is in NC.
In \emph{FOCS}, 650--661, 2018.
\doi{10.1109/FOCS.2018.00068}.

\bibitem{av20}
N. Anari and V. V. Vazirani.
Matching is as easy as the decision problem, in the NC model.
In \emph{ITCS}, LIPIcs 151, Paper~54, 2020.
\doi{10.4230/LIPIcs.ITCS.2020.54}.

\bibitem{berkowitz84}
S. J. Berkowitz.
On computing the determinant in small parallel time using a small number of processors.
\emph{Information Processing Letters} 18(3), 147--150, 1984.
\doi{10.1016/0020-0190(84)90018-8}.

\bibitem{ch87}
C. R. Chegireddy and H. W. Hamacher.
Algorithms for finding $K$-best perfect matchings.
\emph{Discrete Applied Mathematics} 18(2), 155--165, 1987.
\doi{10.1016/0166-218X(87)90017-5}.

\bibitem{cggrt26}
A. Chatterjee, S. Ghosh, R. Gurjar, R. Raj, and T. Thierauf.
Bipartite matching is in NC.
\href{https://image.informatik.htw-aalen.de/~thierauf/Papers/BPM_NC.pdf}{Author manuscript}, November 2026. Electronic Colloquium on Computational Complexity, TR26-100.

\bibitem{edmonds65poly}
J. Edmonds.
Maximum matching and a polyhedron with $0,1$-vertices.
\emph{Journal of Research of the National Bureau of Standards, Section B} 69B(1--2), 125--130, 1965.
\doi{10.6028/jres.069B.013}.

\bibitem{ehtw25}
N. El Maalouly, S. Haslebacher, A. Taubner, and L. Wulf.
On finding $\ell$-th smallest perfect matchings.
In \emph{ESA}, LIPIcs 351, Paper~19, 2025.
\doi{10.4230/LIPIcs.ESA.2025.19}.

\bibitem{gk87}
D. Yu. Grigoriev and M. Karpinski.
The matching problem for bipartite graphs with polynomially bounded permanents is in NC.
In \emph{FOCS}, 166--172, 1987.
\doi{10.1109/SFCS.1987.56}.

\bibitem{hoang10}
T. M. Hoang.
On the matching problem for special graph classes.
In \emph{CCC}, 139--150, 2010.
\doi{10.1109/CCC.2010.21}.

\bibitem{hmt06}
T. M. Hoang, M. Mahajan, and T. Thierauf.
On the bipartite unique perfect matching problem.
In \emph{ICALP}, Lecture Notes in Computer Science 4051, 453--464, 2006.
\doi{10.1007/11786986_40}.

\bibitem{ks26}
S. Kopparty and S. Saraf.
On the CGGRT criterion for detecting bipartite perfect matchings in NC.
\arx{2607.15554}, 2026.

\bibitem{kotzig59}
A. Kotzig.
\href{https://www.dml.cz/manakin/handle/10338.dmlcz/126754}{On the theory of finite graphs with a linear factor. II} (in Slovak).
\emph{Matematicko-fyzik\'alny \v{c}asopis} 9(3), 136--159, 1959.

\bibitem{kvv85}
D. Kozen, U. V. Vazirani, and V. V. Vazirani.
NC algorithms for comparability graphs, interval graphs, and testing for unique perfect matching.
In \emph{FSTTCS}, Lecture Notes in Computer Science 206, 496--503, 1985.
\doi{10.1007/3-540-16042-6_28}.
\href{https://hdl.handle.net/1813/6639}{Cornell technical report TR86-799}, 1986 (corrected).

\bibitem{mr89}
G. L. Miller and J. H. Reif.
\href{https://www.cs.cmu.edu/~guyb/paralg/papers/MillerReif89.pdf}{Parallel tree contraction part~1: fundamentals}.
\emph{Advances in Computing Research} 5, 47--72, 1989.

\bibitem{mvv87}
K. Mulmuley, U. V. Vazirani, and V. V. Vazirani.
Matching is as easy as matrix inversion.
\emph{Combinatorica} 7(1), 105--113, 1987.
\doi{10.1007/BF02579206}.

\bibitem{nguyen19}
L. T. D. Nguy\~{\^e}n.
Constrained path-finding and structure from acyclicity.
\arx{1901.07028}.

\bibitem{nguyen20}
L. T. D. Nguy\~{\^e}n.
Unique perfect matchings, forbidden transitions and proof nets for linear logic with Mix.
\emph{Logical Methods in Computer Science} 16(1), Paper 27, 2020.
\doi{10.23638/LMCS-16(1:27)2020}.

\bibitem{pw26}
Q. Peng and P. Wu.
General perfect matching in quasi-$\mathrm{NC}^2$: Exact counting of shortest augmenting paths in NC and deterministic $\mathrm{NC}^3$ search for one path.
Preprint, Zenodo, December 2026.
\doi{10.5281/zenodo.25542094}.

\bibitem{rv89}
M. O. Rabin and V. V. Vazirani.
Maximum matchings in general graphs through randomization.
\emph{Journal of Algorithms} 10(4), 557--567, 1989.
\doi{10.1016/0196-6774(89)90005-9}.

\bibitem{shevtsov26}
K. Shevtsov.
Matching uniqueness and small optimum families.
Preprint, Zenodo, December 2026.
\doi{10.5281/zenodo.24951009}.

\bibitem{st17}
O. Svensson and J. Tarnawski.
The matching problem in general graphs is in quasi-NC.
In \emph{FOCS}, 696--707, 2017.
\doi{10.1109/FOCS.2017.70}.

\end{thebibliography}
\end{document}